\documentclass[a4paper,11pt]{article}
\pdftrailerid{}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{graphicx,booktabs,xcolor,fancyhdr,enumitem,titlesec,needspace}
\definecolor{ink}{HTML}{152841}
\definecolor{accent}{HTML}{00695F}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,bookmarksopen=true,
 pdfauthor={Cheng Huang},
 pdftitle={A joint test for simple and double zeros of the Riemann zeta function},
 pdfsubject={Simple and double zeros under RH. Joint derivative moments and a formal lower bound.}]{hyperref}
\newcommand{\runninghead}{}
\titleformat{\section}{\fontsize{15}{17}\selectfont\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\fontsize{12.6}{15}\selectfont\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 2pt}{4pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 2pt}{3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=3pt,topsep=4pt,parsep=0pt,label=\textcolor{accent}{\small\textbullet}}
\newsavebox{\mathstore}
\newcommand{\displayfit}[3]{%
  \sbox{\mathstore}{$\displaystyle #3$}%
  \ifdim\wd\mathstore>#2\linewidth
    \typeout{RESIZE #1 \the\wd\mathstore / \the\linewidth}%
    \resizebox{#2\linewidth}{!}{\usebox{\mathstore}}%
  \else\usebox{\mathstore}\fi}
\title{A joint test for simple and double zeros of the Riemann zeta function}
\author{Cheng Huang}
\date{29 December 2026}
\begin{document}
\thispagestyle{plain}

\renewcommand{\runninghead}{Joint test for simple and double zeros}
\hypertarget{Proof}{}\pdfbookmark[0]{A joint test for simple and double zeros of the Riemann zeta function}{outlineProof}
{\sffamily\bfseries\small\color{accent}ANALYTIC NUMBER THEORY\par}
{\fontsize{22}{24}\selectfont\color{ink}\bfseries A joint test for simple and double zeros\\
of the Riemann zeta function\par}
{\large\itshape Cheng Huang\par}
\vspace{.3em}
\hypertarget{status}{}\textbf{Lower bound under RH.}
We combine seven rows using $\zeta''$ with fifteen rows using $\zeta'$.
A rational certificate gives a lower bound of $97.9007072333\%$ for the proportion of zeros
of multiplicity at most two, counted with multiplicity. The Lean theorem \texttt{Joint979.under\_RH} takes
RH as a hypothesis. The finite arithmetic can also be checked independently.
\par
{\small\hyperlink{Mixed}{Mixed moments}\enspace$\cdot$\enspace\hyperlink{Gram}{Gram matrix}\enspace$\cdot$\enspace
\hyperlink{Poisson}{Poisson derivation}\enspace$\cdot$\enspace\hyperlink{Arithmetic}{Arithmetic}\par}
\vspace{5pt}{\color{accent}\hrule height .65pt}\par
\Needspace{5\baselineskip}\section*{1. Statement and idea}

Let $N(A,B)$ count the nontrivial zeros of $\zeta$ with $A<\Im\rho\le B$, with multiplicity. Let $N_{\le 2}(A,B)$ use the same convention and restrict to zeros with multiplicity one or two. A double zero contributes two to each count.

\textbf{Theorem under RH.} Each of the lower limits
\begin{equation*}\displayfit{Proof1}{.996}{%
\liminf_{T\to\infty}\frac{N_{\le2}(T,2T)}{N(T,2T)},\qquad
\liminf_{T\to\infty}\frac{N_{\le2}(0,T)}{N(0,T)}
}\end{equation*}
is at least $979/1000$. The rational fit below gives the stronger bound $c=0.97900707233356468\ldots$.

A zero of order at least three kills both $\zeta'$ and $\zeta''$. This allows us to use both derivatives in a single sum of squares on the union of the simple and double zeros. Projecting onto the simple zeros alone would require every row to vanish at double zeros and would invalidate the second derivative rows. The other half of the proof uses the contribution of the central zero to a matrix explicit formula. Reflecting a short interval into the opposite half and conjugating its coefficient adds useful quadratic inequalities without requiring moments of words longer than one.

The method builds on \href{https://arxiv.org/abs/2611.34546}{Xu's local multiplicity test and long mixed moments}, the \href{https://doi.org/10.2140/ant.2022.16.1589}{twisted moment of Heap, Li and Zhao} and \href{https://github.com/josusanmartin/riemann/blob/b1a98d615a8cc9d7a3e9da20b4d31ad3701d141b/submissions/knausgard-rh-wave2-stva217-k30-s33-simple-or-double/proof/Solution.lean}{Knausgård's public STVA217 proof}. The mixed moment is proved in \hyperlink{Mixed}{Mixed}. For the detector Gram matrix, \hyperlink{Gram}{Gram} and the independent \hyperlink{Poisson}{Poisson derivation} give two ways to reach the same formula.

\Needspace{5\baselineskip}\section*{2. Height convention and observables}

Write $X_0=T/(2\pi)$, $L=\log X_0$ and $u_n=\log n/L$. Fix a nonzero, nonnegative $W\in C_c^\infty((1,2))$. Use the positive linear functional
\begin{equation*}\displayfit{Proof2}{.996}{%
E_T A=\frac{1}{X_0 L\int W}
   \sum_{\rho=1/2+i\gamma} W(\gamma/T) A(\rho).
}\end{equation*}
Zeros in this sum are counted with multiplicity. In particular $E_T1=1+O_W(1/L)$ by Riemann--von Mangoldt. In the two supporting notes one may normalize $W$ to have integral one.

Take $0<\psi<1$ and $0<\theta<1/2$ fixed before taking the height limit. In the endpoint calculations we subsequently let $\psi\uparrow1$ and $\theta\uparrow1/2$. All implied constants in the height argument may depend on the fixed lengths and tapers.

A letter of degree $d\ge1$ and kernel $K(t)$ has squarefree version
\begin{equation*}\displayfit{Proof3}{.996}{%
A_{K,\psi}(\rho)=\sum_{p_1<\cdots<p_d}
 \psi^{-d}K\left(\frac{\sum u_{p_i}}{\psi}\right)
 \left(\prod u_{p_i}\right)(p_1\cdots p_d)^{-\rho}.
}\end{equation*}
The width is the right endpoint of the support of $K$. For degree one we use the full von Mangoldt version, including prime powers. Its summand for $p^a$ is $\psi^{-1}u_p K(u_{p^a}/\psi)(p^a)^{-\rho}$. In particular the numerator in $u_p$ is $\log p$, even at higher powers.

\begin{center}\renewcommand\arraystretch{1.22}\begin{tabular}{cclc}\toprule
Index & Degree & Kernel on $t>0$ & Width\\
\midrule
$0$ & 0 & constant letter $z_0=1$ & 0\\
$1$ & 1 & $t\,1_{t\le1/2}$ & $1/2$\\
$3$ & 2 & $1_{t\le1/2}$ & $1/2$\\
$4$ & 2 & $(t/2)1_{t\le1/2}$ & $1/2$\\
$5$ & 3 & $1_{t\le1/2}$ & $1/2$\\
$7+k$ with $0\le k\le9$ & 1 & $(1/10-\lvert t-k/10\rvert)_+$ & $(k+1)/10$\\
\bottomrule\end{tabular}\end{center}

Let $z_i$ denote these letters. Write $J_k=z_{7+k}$ and $d_i$ for the width of $z_i$. The vector $v$ consists of all 70 products $z_i z_j$ with $i\ge j$ and $d_i+d_j\le1$, in increasing lexicographic order. Indices 2 and 6 are unused. Put $S=\{0,1,3,4,5,7,8,9,10,11\}$, the indices of width at most $1/2$.

The 22 detector rows are
\begin{equation*}\displayfit{Proof4}{.996}{%
F_{i,m,r}(\rho)=\frac{\zeta^{(i)}(\rho)}{L^i}
 \sum_n\mu(n)n^{-\rho} f_m(u_n) w_r(n),\qquad
 w_0(n)=1,\quad w_r(n)=\sum_{p\mid n}u_p^r\quad(r>0).
}\end{equation*}
Here $f_m$ will approach $(1-u/\theta)_+^m$ for $u\ge0$. First take smooth tapers vanishing in a neighborhood of $\theta$, extended smoothly to the left of zero. The extension has no effect on the coefficients. The ordered triples are

\begin{itemize}
\item $(1,m,0)$ for $m=1,\ldots,6$,
\item $(1,m,r)$ for $1\le m\le3$ and $r=2,3,4$, in that order with $r$ varying fastest,
\item $(2,1,0),(2,3,0),(2,4,0),(2,5,0),(2,1,2),(2,1,4),(2,2,2)$.
\end{itemize}

In $E_T$, take the real parts of $vv^*$, $Fv^*$, $FF^*$ entrywise. Their limits, with the height limit taken first, smoothing removed second and support endpoints taken last, are denoted $O,B,H$ respectively. Their sizes are $70\times70$, $22\times70$ and $22\times22$. Sections 3--4 justify the limits and the local test. Section 5 uses just these inputs and exact rational arithmetic.

\Needspace{5\baselineskip}\section*{3. Justification of the three tables}

\Needspace{4\baselineskip}\subsection*{3.1. Word coefficients and prime powers}

Every word has support $n\le e^{\psi L}$. Its coefficients $a_n$ satisfy
\begin{equation*}\displayfit{Proof5}{.996}{%
|a_n|\ll1,\qquad \omega(n)\le6\ \text{on the support},\qquad
 \sum_n |a_n|/n\ll1.
}\end{equation*}
Indeed each slot contributes at most a constant times $u_p$. Once slots are assigned to the at most six primes of $n$, the choices of exponents for $j$ slots assigned to $p^a$ number at most $O((1+a)^{j-1})$. The weight $u_p^j$ absorbs that number since $a u_p\le\psi$. The absolute harmonic sum is bounded by products of $\sum_{p^a\le T} u_p/p^a\ll1$. The portion with a prime power $a\ge2$ has harmonic sum $O(1/L)$ since $\sum_p\log p/(p(p-1))<\infty$. Tuples having the same prime in two ordinary prime slots cost $O(1/L^2)$ by $\sum_p u_p^2/p^2\ll L^{-2}$. These estimates apply to the coefficients before taking any cancellations.

For two word polynomials with real coefficients $a_n,c_n$, \href{https://arxiv.org/pdf/2611.34546v3#page=8}{Xu, Lemma 2.5} and partial summation give
\begin{equation*}\displayfit{Proof6}{.905}{%
E_T(A\overline C)
 =\sum_n\frac{a_nc_n}{n}
 -\sum_{\ell,n}\frac{\Lambda(\ell)}{L\ell n}
 (a_{\ell n}c_n+a_n c_{\ell n}) + o(1).
}\tag{1}\end{equation*}
The height error from that lemma after normalization is $O(T^{\psi-1}L^2)$, and the replacement of the mass by one is harmless. All the sums in (1) are bounded in absolute value. For the off-diagonal use $\sum_{\ell\mid m}\Lambda(\ell)=\log m$ or $\sum_{\ell\le T}\Lambda(\ell)/\ell\ll L$ according to which coefficient is held fixed. Thus a portion of either polynomial with absolute harmonic sum $o(1)$ contributes $o(1)$. This justifies working with mutually distinct prime slots within each word in (1). For the mixed table the same deletion follows from the uniform estimate (14) of \hyperlink{Mixed}{Mixed}. The window inequality in Section 4 will still use the original prime-power letters.

\Needspace{4\baselineskip}\subsection*{3.2. Ordinary pairings}

At the endpoint, take two products of letters on opposite sides. Their degrees are the numbers of prime slots, counted separately from the widths. For equal total degrees only the diagonal of (1) contributes. Make a $2\times2$ table of numbers $n_{ab}$ of primes shared between left letter $a$ and right letter $b$. Its margins are the four degrees. Each entry $n$ contributes a variable $x$ with measure
\begin{equation*}\displayfit{Proof7}{.996}{%
d\nu_0=\delta_0,\qquad
 d\nu_n(x)=\frac{x^{2n-1}}{n!\,(2n-1)!}\,dx\quad(n>0).
}\end{equation*}
Integrate the four kernels, using the two row sums and the two column sums as their respective arguments, against these four measures. Sum over all admissible tables. This follows by ordering the primes inside each group, which supplies $1/n!$, and passing from $\sum_p u_p^2\delta_{u_p}/p$ to $x\,dx$ on each compact interval. Pushing the product of $n$ such measures to the coordinate sum gives the remaining density by the beta integral. Any equality between two otherwise independent primes costs $o(1)$ since the largest atom tends to zero. No additional choice of a permutation inside a group is needed.

If the degree on the left exceeds that on the right by one, the off-diagonal in (1) has one surplus prime on the left. Sum over its possible letters, each with sign minus, and lower that letter from degree $d$ to $d-1$ by replacing its kernel with
\begin{equation*}\displayfit{Proof8}{.996}{%
(\mathcal D K)(x)=\int_0^\infty y K(x+y)\,dy.
}\end{equation*}
Its own factor $u_p$ and the explicit formula's $\log p/L$ together supply $y\,dy$. If $d=1$, evaluate at $x=0$. There is one choice of the unmatched prime in each actual pair of squarefree integers with prime ratio. This explains the absence of a factor $d$ when the prime tuples are ordered increasingly. Reverse the two sides if necessary. All larger degree differences give zero.

For strict $\psi$ the same rule uses $\psi^{-d}K(x/\psi)$ for degree $d$ before lowering. The endpoints follow by dominated convergence on compact simplices. The code \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/ordinary.py}{ordinary.py} expands the kernels into monomials before integrating. It treats each empty group as an atom. If all four groups are nonempty their four cutoffs are $1/2$, and conditioning on which off-diagonal variable is larger gives two beta integrals.

\Needspace{4\baselineskip}\subsection*{3.3. Mixed and detector pairings}

For each row and word, \hyperlink{Mixed}{Mixed, Sections 1--5} evaluate $E_T(F_i\overline{v_a})$. This is where the length of the word can be arbitrarily close to $T$ on a logarithmic scale. The direct argument works with either derivative. It retains the forward-prime term and the zero-extra-prime term separately. In particular, a finite difference of order four annihilates the cubic principal polynomial. For a second derivative and an unmarked taper $f$ the empty word has limit $-f(0)/3-\int_0^\theta f(v)\,dv$.

The separate \hyperlink{Gram}{Gram calculation} gives $E_T(F_i\overline{F_j})$ for the two possible derivative orders on each side. A divided difference resolves collisions of the shift parameters, and ordinary beta integrals evaluate the resulting coefficients. Both ordered mixed entries with derivative orders $(1,2)$ and $(2,1)$ are retained. The same-prime contribution when both sides have a mark carries a plus sign.

For clarity about the limiting procedure, keep $\theta,\psi$ fixed. Approximate the finitely many polynomial tapers in $H^1(0,\theta)$ by smooth ones zero near the upper endpoint. By the trace condition $f(\theta)=0$ the convergence is uniform on $[0,\theta]$. Consequently the mixed formulas, including the trace at zero, converge. The Gram formulas converge by (7) of \hyperlink{Gram}{Gram}. It is the limiting \textbf{numbers} in the inequality that undergo this approximation. We need no uniform height error as the tapers change. Then let the lengths increase to their endpoints. For the mixed integrals the only moving boundaries away from fixed atoms are finitely many hyperplanes of measure zero. Polynomial tapers have a continuous value zero at their upper edge. For the Gram integrals (8) of \hyperlink{Gram}{Gram} gives continuity explicitly.

The checks \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/mixed.py}{mixed.py} and \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/gram.py}{gram.py} reconstruct the two tables with rational arithmetic. A recipe for reducing the mixed table to rational sums appears in \hyperlink{Arithmetic}{Arithmetic}.

\Needspace{5\baselineskip}\section*{4. A local inequality on zeros of order at least three}

Here we give the orientation, dilation and error term of the window calculation. These matter when some coefficients are conjugated. Take $I_a=[-1/2+a/10,-1/2+(a+1)/10]$, $0\le a<10$. Write
\begin{equation*}\displayfit{Proof9}{.905}{%
K_{ab}=\frac{1_{a=b}}{10}-\frac{3}{100}
    -1_{a\ge b}J_{a-b}-1_{a\le b}\overline{J_{b-a}}.
}\tag{2}\end{equation*}
The $J$'s include prime powers at the strict scale $\psi$. The first term is deliberately written at the endpoint scale.

\textbf{Window inequality.} If $\rho=1/2+i\gamma$ has multiplicity at least three and $T\le\gamma\le 2T$, then, for every complex vector $b$,
\begin{equation*}\displayfit{Proof10}{.905}{%
\sum_{a,c} K_{ac} b_a\overline{b_c}
 \ \ge\ -\left(\frac{\psi^{-1}-1}{10}+O_\psi(1/L)\right)
            \sum_a |b_a|^2.
}\tag{3}\end{equation*}
To see this, take $g(x)=\sum b_a1_{I_a}(x)$ and $g_\psi(x)=\psi^{-1}g(x/\psi)$. Endpoints shared by two intervals have measure zero. Apply \href{https://arxiv.org/pdf/math/0511092#page=3}{Goldston--Gonek, Lemma 1} to the entire continuation of
\begin{equation*}\displayfit{Proof11}{.996}{%
h(t)=\left|\int g_\psi(x)\exp(i x(t-\gamma)L)\,dx\right|^2.
}\end{equation*}
The continuation is the product of the transform with its Schwarz reflection. The transform of a box is a difference of exponentials divided by the frequency with a removable singularity. In particular $h$ has quadratic decay in any fixed horizontal strip. RH makes the zero sum nonnegative term by term. The central contribution alone is $m_\rho|\sum b_a|^2/100$.

For the gamma term put $v=(t-\gamma)L/(2\pi)$. Plancherel gives the mass $\sum|b_a|^2/(10\psi)$ in the $v$ variable. The square transform is bounded by $C_\psi(1+|v|)^{-2}\sum |b_a|^2$. On $|t-\gamma|\le T/2$, Stirling's formula gives $\log(T/(2\pi))+O(1)$ for the gamma bracket. The complementary integral contributes $O_\psi(1/L)\sum |b_a|^2$ after normalization, by the displayed decay and the global $O(\log(2+|t|))$ bound for the bracket. The pole terms cost $O_\psi(e^{\psi L/2}/(TL)^2)\sum |b_a|^2$. These estimates are uniform in $b$, allowing the choice to depend on the zero.

For a positive prime frequency the correlation at $u=\log n/L>0$ is
\begin{equation*}\displayfit{Proof12}{.996}{%
\int g_\psi(x)\overline{g_\psi(x-u)}\,dx
 =\sum_{a\ge c} b_a\overline{b_c}
   \psi^{-1}\left(1/10-\left|u/\psi-(a-c)/10\right|\right)_+.
}\end{equation*}
Its coefficient in the explicit formula is $-\Lambda(n)n^{-\rho}/L$. The negative frequency gives the conjugate term. These are exactly the two terms in (2), including both orientations when $a=c$. Replacing $m_\rho$ by its lower bound 3 proves (3).

\Needspace{4\baselineskip}\subsection*{Applying the matrix inequality}

Use the following row lists in order by $i$, then by $a$.

\begin{itemize}
\item The full list has the 75 pairs $(a,i)$ with $0\le a<10-10d_i$.
\item The half list has the 50 pairs $(a,i)$ with $0\le a<5$ and $i\in S$.
\end{itemize}

Write $e_a$ for a coordinate vector in ten dimensions, $x_{ai}=e_a z_i$ and $x^\sigma_{ai}=e_a z_i+\sigma e_{9-a}\overline{z_i}$ for $\sigma=+1,-1$. For a real symmetric matrix $D$ and a list $x$ of vectors define
\begin{equation*}\displayfit{Proof13}{.905}{%
\mathcal L(D,x)=\sum_{u,v}D_{uv}\Re\sum_{a,c}K_{ac}x_{u,a}\overline{x_{v,c}},
 \qquad
 Q=\mathcal L(L_{\rm full},x)
 +\tfrac12\mathcal L(L_+,x^+)+\tfrac12\mathcal L(L_-,x^-).
}\tag{4}\end{equation*}
Here $L_{\rm full},L_+,L_-$ are the three rational tables named \texttt{Lfull}, \texttt{Lp}, \texttt{Lm} in the data. For a positive semidefinite $D$ write it as a sum of real rank-one positive semidefinite matrices, and apply (3) to the corresponding linear combinations of rows. There are finitely many fixed coefficients. Equations (1) and (3) imply, with $\chi=1_{m_\rho\ge3}$,
\begin{equation*}\displayfit{Proof14}{.905}{%
\liminf_{T\to\infty} E_T(\chi Q)
   \ge -C(\psi^{-1}-1)\sum_i \lim_{T\to\infty} E_T |z_i|^2.
}\tag{5}\end{equation*}
The constant $C$ depends only on the three fixed matrices and row maps. The sum is bounded as $\psi\uparrow1$ by Section 3. Thus even though we impose no sign on the limiting distribution of individual multiplicities, the negative error in (5) goes to zero.

The reflection simplifies exactly. The half-list entry after the factor $1/2$ in (4) is
\begin{equation*}\displayfit{Proof15}{.996}{%
\Re(K_{ab}z_i\overline{z_j})
 +\sigma\,\Re\left(z_i z_j\overline{(-3/100-J_{9-a-b})}\right).
}\end{equation*}
Indeed $K_{9-a,9-b}=\overline{K_{ab}}$, and $9-a>b$ on the half list. The mixed term puts the high-index hat on the opposite side from $z_i z_j$. This avoids a triple product on one side. For the full list $a\ge b$ implies $d_i+(a-b+1)/10\le1$. The corresponding statement holds with the two sides reversed. Every side is therefore represented in the 70 words.

\Needspace{5\baselineskip}\section*{5. The certificate and the conclusion}

For a real symmetric matrix $A$ write $[A]_y=\sum_{a,b}A_{ab}\Re(y_a\overline{y_b})$. Set $R=(\Re(z_i\overline{z_j}))_{i,j\in S,\,i\ge j}$ and $I=(\Im(z_i\overline{z_j}))_{i,j\in S,\,i>j}$ in lexicographic order. Their dimensions are 55 and 45. The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/Finite979.json}{data} and \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/check.py}{checker} give the following identities for arbitrary complex letters with $z_0=1$.
\begin{equation*}\displayfit{Proof16}{.905}{%
\begin{aligned}
  [Z]_v-[\Omega]_v+[R_0]_R+[I_0]_I &= 1,\\
  [Z_{\rm bad}]_v-[\Omega]_v+[R_2]_R+[I_2]_I+Q &= 0.
\end{aligned}
}\tag{6}\end{equation*}
The matrix $\Omega$ can be indefinite. $Z,Z_{\rm bad},R_0,I_0,R_2,I_2$ and the three matrices in (4) are positive definite. The subscript 2 on the last pair of real and imaginary matrices is a zero-based \textbf{class index} denoting multiplicity at least three.

For the fixed $22\times70$ rational matrix $X$ in \texttt{fit}, form $u=X^\top F$ and define
\begin{equation*}\displayfit{Proof17}{.996}{%
A=2\sum_{a,b} Z_{ab}\Re(u_a\overline{v_b})-[Z]_u.
}\end{equation*}
The nonnegativity of $[Z]_{v-u}$ gives $A\le[Z]_v$. If $m_\rho\ge3$ then $F=0$ and $A=0$. Apply the first line of (6) on the good zeros and the second on the others. This gives one pointwise inequality valid on every zero,
\begin{equation*}\displayfit{Proof18}{.905}{%
1_{m_\rho\le2}\ \ge\ A-[\Omega]_v+\chi Q.
}\tag{7}\end{equation*}
For example, at a bad zero the right side equals $-[Z_{\rm bad}]_v-[R_2]_R-[I_2]_I$. On a double zero the first line is used without requiring the second derivative to vanish.

Average (7) and apply (5) followed by the limits of Section 3. With $\langle A,B\rangle=\sum_{a,b}A_{ab}B_{ab}$ the result for every fixed nonnegative nonzero $W$ is
\begin{equation*}\displayfit{Proof19}{.996}{%
\liminf_{T\to\infty}E_T1_{m_\rho\le2}\ge
 c=\left\langle Z,X^\top(2B-HX)\right\rangle-\langle\Omega,O\rangle .
}\end{equation*}
The lower limit on the left does not depend on $\theta,\psi$ or the approximating tapers. The right side has no remaining local error. The checker proves
\begin{equation*}\displayfit{Proof20}{.996}{%
\begin{aligned}c&=\frac{197330982474706958729601533343606977031629800518221358809689}
          {201562366658238881722503186528337920000000000000000000000000}
 \\[3pt]&\ge\ 0.979007072333564\ >\ \frac{979}{1000}+\frac{7}{10^6}.\end{aligned}
}\end{equation*}
The fit is stored exactly. No correctness assumption on a numerical optimizer or an approximate inverse enters (7). For comparison, for this fixed choice of the other tables, using $H^{-1}B$ gives $0.979007072337045\ldots$. The gain is $\langle Z,(X-H^{-1}B)^\top H(X-H^{-1}B)\rangle$. This comparison does not optimize over other test families or certificates.

Finally choose $0\le W\le1$ with $\int W$ arbitrarily close to 1 from below. Riemann--von Mangoldt gives $N(T,2T)\sim X_0 L$. Thus $N_{\le2}(T,2T)/N(T,2T)$ has lower limit at least $c\int W$, hence at least $c$. Given $\epsilon>0$, add the lower bound with $c-\epsilon$ over the half-open dyadic intervals $(T/2^{j+1},T/2^j]$ whose lower endpoints exceed the fixed height threshold. The uncovered initial range has bounded zero count depending only on the threshold, so division by $N(0,T)$ and passage to the limit yield the cumulative bound as well.

\subsection*{Sources and reproducibility}
The equation numbers in each supporting note are local to that note. The Poisson
derivation continues the numbering of the Gram note. The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/tree/0cdac590bb6bb4bb9d73953439d690982ef5a158}{companion repository} (commit \texttt{0cdac590bb6b}) contains the \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/proof/Solution.lean}{Lean theorem}, the \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/Finite979.json}{rational data} and the \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/guide/ProofMap.md}{proof map}. To reproduce the finite calculation, run \texttt{python -B verification/check.py} at the repository root.
\begin{itemize}
\item D.~A. Goldston and S.~M. Gonek.
\href{https://arxiv.org/abs/math/0511092}{A note on $S(T)$ and the zeros of the Riemann zeta-function}.
See Lemma 1 for the explicit formula.
\item W. Heap, J. Li and J. Zhao.
\href{https://doi.org/10.2140/ant.2022.16.1589}{Lower bounds for discrete negative moments of the Riemann zeta function}.
Algebra \& Number Theory \textbf{16} (2022), Theorem 5.
The \href{https://arxiv.org/abs/2003.09368}{preprint} uses different numbering.
\item K.~M. Knausgård.
\href{https://github.com/josusanmartin/riemann/blob/b1a98d615a8cc9d7a3e9da20b4d31ad3701d141b/submissions/knausgard-rh-wave2-stva217-k30-s33-simple-or-double/proof/Solution.lean}{STVA217 simple-or-double proof in Lean}, 25 December 2026.
Our approach uses its local inequalities and analytic framework.
\item Y. Xu. \href{https://arxiv.org/abs/2611.34546v3}{Simple zeros of the Riemann zeta-function:
a local multiplicity test and long mixed moments}. See Lemma 2.5 and Theorem 5.1.
\end{itemize}

\subsection*{Verification and disclosure}
The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/guide/Verification.md}{local verification report} documents the Lean 4.35.0 proof with RH as an explicit hypothesis. In a separate \href{https://www.riemannzeta.fun/methodology}{leaderboard run} the statement and axiom checks passed and nanoda checked 227,855 declarations without error. On 29 December 2026 the job timed out after three hours. The final Lean replay remained unconfirmed. No leaderboard certification is claimed.

OpenAI GPT-6.3 Astra (Codex) was used for the mathematical investigation, the calculations, the Lean formalization and most of the writing. No part of the mathematical content has yet been checked and understood by a human.

{\small \copyright\ 2026 Cheng Huang. The paper and its \LaTeX{} source are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The licenses of the linked software and third-party material are unchanged.\par}

\clearpage
\renewcommand{\runninghead}{Mixed moments at the zeros}
\hypertarget{Mixed}{}\pdfbookmark[0]{Mixed moments for the first two zeta derivatives}{outlineMixed}
{\sffamily\bfseries\small\color{accent}SUPPORTING NOTE 1\par}
{\fontsize{19}{22}\selectfont\color{ink}\bfseries Mixed moments for the first two zeta derivatives\par}\vspace{3pt}
\textbf{Scope.} This note proves the mixed-moment formula used in \hyperlink{Proof}{the joint test}, including the prime marks and the constant word. It also handles products with repeated primes. See also the \hyperlink{Gram}{detector Gram limits} and the \hyperlink{Arithmetic}{finite computations}.

\Needspace{5\baselineskip}\section*{1. Statement}

Assume RH. Fix $0<\theta<1/2$, $0<\psi<1$, and write
\begin{equation*}\displayfit{Mixed1}{.996}{%
X_0=T/(2\pi),\qquad L=\log X_0,\qquad
 u_x=\log x/L,\qquad e(x)=\exp(2\pi i x).
}\end{equation*}
Take $W\in C_c^\infty((1,2))$, nonnegative, with integral one. Use
\begin{equation*}\displayfit{Mixed2}{.996}{%
\mathcal E_T G=\frac1{X_0L}\sum_{\rho=1/2+i\gamma} W(\gamma/T)G(\rho)
}\end{equation*}
with zeros counted with multiplicity. By Riemann--von Mangoldt the normalization agrees asymptotically with division by the weighted number of zeros.

Let $f$ be bounded, supported on $[0,\theta]$, with finitely many discontinuities. In particular the truncated polynomial tapers are allowed. Put $w_0(h)=1$ and $w_r(h)=\sum_{p\mid h} u_p^r$ for fixed integer $r\ge2$, where $p$ denotes a prime. For $i=1,2$ take
\begin{equation*}\displayfit{Mixed3}{.996}{%
b(h)=\mu(h)f(u_h)w_r(h),\qquad
 F_{i,f,r}(\rho)=L^{-i}\zeta^{(i)}(\rho)\sum_h b(h)h^{-\rho}.
}\end{equation*}
The coefficients $b(h)$ are uniformly bounded since $\sum_{p\mid h}u_p\le u_h$. For a fixed degree $d\ge0$ let
\begin{equation*}\displayfit{Mixed4}{.996}{%
A(s)=\sum_{p_1<\cdots<p_d}
    \Big(\prod_{\ell=1}^d u_{p_\ell}\Big)K(u_{p_1},\ldots,u_{p_d})
      (p_1\cdots p_d)^{-s}.
}\end{equation*}
Here $K$ is real, bounded, symmetric, Riemann integrable and supported where $x_\ell\ge0,\ \sum x_\ell\le\psi$. For $d=0$ take $A=K=1$.

Given $S\subseteq\{1,\ldots,d\}$, put
\begin{equation*}\displayfit{Mixed5}{.996}{%
s=\sum_{\ell\in S}x_\ell,\quad u=\sum_{\ell\notin S}x_\ell,\quad
 V=\sum_{\ell\notin S}x_\ell^2,\quad U=\sum_{\ell\notin S}x_\ell^3,\quad
 I_k(s)=\int_0^\infty v^k f(s+v)\,dv.
}\end{equation*}
Define
\begin{equation*}\displayfit{Mixed6}{.996}{%
\begin{aligned}
 D_1&=f(s)(1/2-u+u^2/2-V)+(1-u)I_0(s),\\
 D_2&=f(s)(u^2-2u^3/3+2uV-U-1/3)+(u^2-1)I_0(s).
 \end{aligned}
}\end{equation*}
For $r=0$ let $D_{i,0}=D_i$. For $r\ge2$ let $w=\sum_{\ell\in S}x_\ell^r$ and set
\begin{equation*}\displayfit{Mixed7}{.996}{%
\begin{aligned}
 D_{1,r}&=wD_1+(1-u)I_r(s)-\frac{r-1}{2(r+1)}I_{r+1}(s),\\
 D_{2,r}&=wD_2+(u^2-1)I_r(s)+\frac{r-1}{r+1}I_{r+1}(s)
               -\frac{r-1}{3(r+2)}I_{r+2}(s).
 \end{aligned}
}\end{equation*}
Then
\begin{equation*}\displayfit{Mixed8}{.905}{%
\boxed{\displaystyle
 \lim_{T\to\infty}\mathcal E_T(F_{i,f,r}\overline{A})
  =\frac1{d!}\int_{\mathbb R_+^d}K(x)
        \sum_{S\subseteq[d]}(-1)^{|S|}D_{i,r}\,dx.}
}\tag{1}\end{equation*}
For the empty word use the value at the empty tuple, including $f(0)$ as defined. In particular the unmarked second-derivative mean is $-f(0)/3-I_0(0)$.

The starting point for comparison is \href{https://arxiv.org/pdf/2611.34546v3#page=14}{Xu, Theorem 5.1 and Section 5.3}. The proof here uses the explicit formula and Poisson summation in the spirit of the public \href{https://github.com/josusanmartin/riemann/blob/b1a98d615a8cc9d7a3e9da20b4d31ad3701d141b/submissions/knausgard-rh-wave2-stva217-k30-s33-simple-or-double/proof/Solution.lean}{Knausgård proof}. One argument treats all numerator lengths up to $T^\psi$. It uses neither a shifted zeta moment nor a zero-free hypothesis for Dirichlet $L$-functions. Constants in estimates may depend on the fixed data. Ineffectivity enters through Siegel--Walfisz.

\Needspace{5\baselineskip}\section*{2. Reduction to an exponential sum}

Temporarily allow any real coefficients $y_n$ of $A$ with
\begin{equation*}\displayfit{Mixed9}{.905}{%
n\le T^\psi,\qquad |y_n|\ll1,\qquad
 \omega(n)\ll1\ \text{on the support},\qquad \sum_n |y_n|/n\ll1 .
}\tag{2}\end{equation*}
These hold for the word in Section 1 by Mertens' theorem. For each $h,n$ put
\begin{equation*}\displayfit{Mixed10}{.996}{%
g=(h,n),\quad h=gH,\quad n=gP,\quad D=u_H-u_P,\quad X=HX_0/P .
}\end{equation*}
Only squarefree $h\le T^\theta$ occur, so $(H,n)=1$ and $(H,g)=1$. We permit $(g,P)>1$. With $\lambda(q)=\Lambda(q)/L$ define
\begin{equation*}\displayfit{Mixed11}{.996}{%
\begin{gathered}A_k(m)=\sum_{q\mid m}\lambda(q)u_q^k \quad(k=1,2),\\ C_1(D,m)=-D^2+A_1(m),\qquad
 C_2(D,m)=-D^3+2D A_1(m)-A_2(m).\end{gathered}
}\end{equation*}
We claim
\begin{equation*}\displayfit{Mixed12}{.905}{%
\begin{aligned}
 \mathcal E_T(F_{i,f,r}\overline A)
 &= -\sum_n\frac{y_n}{n}\sum_{h\mid n}b(h)
       \sum_{q\mid n/h}\lambda(q)(-u_{n/(hq)})^i\\
 &\quad+\frac1{X_0}\sum_{h,n}\frac{b(h)y_n}{h}
      \sum_{m\ge1}e(Pm/H)W(m/X) C_i(D,m)+o(1).
\end{aligned}
}\tag{3}\end{equation*}
In particular no terms supported only on simple zeros have been discarded.

\Needspace{4\baselineskip}\subsection*{2.1. Truncation and explicit formula}

Choose $0<\delta<1/10$ and $Y=T^{1+\delta}$. Take a smooth function $\phi$ on $[0,\infty)$ equal to one on $[0,1]$ and zero on $[2,\infty)$. Uniformly on $s=1/2+it,\ T\le t\le2T$, for every fixed $B$,
\begin{equation*}\displayfit{Mixed13}{.996}{%
L^{-i}\zeta^{(i)}(s)
    =\sum_{\ell\ge1}(-u_\ell)^i\phi(\ell/Y)\ell^{-s}+O_B(T^{-B}).
}\end{equation*}
Indeed apply Euler--Maclaurin to $x^{-s}(1-\phi(x/Y))$ first for $\Re s>1$, then continue. All endpoint derivatives vanish at the lower endpoint. With $k$ derivatives the remainder for $1/4\le\Re s=\sigma\le3/4$ is $O_k(Y^{1-\sigma}((1+|s|)/Y)^k)$. The integral term, continued by one integration by parts, is a multiple of $Y^{1-s}/(1-s)$ times the Mellin transform of a smooth function supported on $[1,2]$, with arbitrarily rapid decay in $t$. Take $k$ large and apply Cauchy's estimate on fixed small circles.

Replace the height weight after truncation by
\begin{equation*}\displayfit{Mixed14}{.996}{%
W_T(z)=\pi^{-1/2}\int_{\mathbb R} W(t/T)e^{-(t-z)^2}\,dt .
}\end{equation*}
On the real axis the difference is $O(T^{-2})$, and outside $[T/2,3T]$ this new weight has Gaussian decay. The product of the three Dirichlet polynomials is $O((Y T^{\theta+\psi})^{1/2})$ on the critical line. Thus the normalized replacement error is $o(1)$, by Riemann--von Mangoldt. For $\widehat W(v)=\int W(t)e^{-ivt}\,dt$, the Fourier transform of $W_T$ is $T\widehat W(Tv)e^{-v^2/4}$.

Apply \href{https://arxiv.org/pdf/math/0511092#page=3}{Goldston--Gonek, Lemma 1} to $W_T(t)e^{-it\log(\ell h/n)}$. The real-axis condition in that lemma is handled by applying it separately to the cosine and sine factors. The test is entire and has Gaussian decay at both ends in each fixed horizontal strip. Our Fourier convention absorbs $2\pi$ into the frequency argument. The poles at $t=\pm i/2$ are exponentially suppressed. The gamma integrand has factor
$\Re\Gamma'/\Gamma(1/4+it/2)-\log\pi$, which is $\log(t/2\pi)+O(T^{-2})$ on $[T/2,3T]$ and whose derivatives of order $k\ge1$ there are $O_k(T^{-k})$ by Stirling. Unless $\ell h=n$, the frequency has modulus $\gg T^{-\psi}$. Repeated integration by parts, using the corresponding derivative bounds $O_k(T^{-k})$ for $W_T$ and Gaussian tails, saves arbitrary powers after summation. The gamma diagonal gives
\begin{equation*}\displayfit{Mixed15}{.905}{%
\sum_n\frac{y_n}{n}\sum_{h\mid n} b(h)(-u_{n/h})^i+O(1/L).
}\tag{4}\end{equation*}
Here and below the number of squarefree divisors of $n$ in (2) is bounded.

The two prime frequencies are $\log(\ell hq/n)$ and $\log(\ell h/(nq))$, with multiplier $-\Lambda(q)/(2\pi\sqrt q)$ before zero normalization. Terms with $q>T^{10}$ are negligible to arbitrary powers by the Gaussian factor in the transform, since both log frequencies then have size $\gg\log q$. For the first frequency only $\ell hq=n$ survives by the same spacing estimate. This gives precisely the first line of (3).

\Needspace{4\baselineskip}\subsection*{2.2. Poisson summation for the other prime frequency}

Write $B=nq/h$. Terms with $B>4Y$ are negligible by rapid decay since $\ell\le2Y$. Apply Poisson summation in $\ell$, extending the summand by zero to the nonpositive axis. The factor $\exp(-\log^2(\ell/B)/4)$ ensures smoothness at zero. With the substitution $\ell=B e^{v/T}$, the contribution becomes
\begin{equation*}\displayfit{Mixed16}{.996}{%
-\frac1{X_0}\sum_{h,n,q}\frac{b(h)y_n}{h}\lambda(q)
          \sum_{j\in\mathbb Z}J_j(B),
}\end{equation*}
where the stated restrictions on $q,B$ are understood and
\begin{equation*}\displayfit{Mixed17}{.996}{%
J_j(B)=\frac1{2\pi}\int_{\mathbb R}\widehat W(v)
  e^{v/(2T)-v^2/(4T^2)}(-u_B-v/(TL))^i
  \phi(Be^{v/T}/Y)e(jB e^{v/T})\,dv .
}\end{equation*}
The factor $1/h$ is exactly $\sqrt{B}/\sqrt{hnq}$. The sign of the phase corresponds to writing the Poisson sum with positive integer frequencies and their negatives.

Uniformly in this range,
\begin{equation*}\displayfit{Mixed18}{.996}{%
\begin{aligned}
 J_j(B)&\ll_k(1+|j|B/T)^{-k},\\
 J_j(B)&=e(jB)(-u_B)^i\phi(B/Y) W(2\pi jB/T)
                  +O\big(T^{-1}(1+|j|B/T)\big).
 \end{aligned}
}\end{equation*}
For the first bound, integrate by parts using the reciprocal phase derivative $T e^{-v/T}/(2\pi i j B)$. The Gaussian controls every fixed exponential in $v/T$, the differentiated cutoff is bounded, and $\widehat W$ and its derivatives are rapidly decreasing. For the second bound Taylor expand the nonoscillatory factors about $v/T=0$ and use
$\left| e^{v/T}-1-v/T\right|\le(v/T)^2 e^{|v|/T}$ in the phase. The resulting integral errors are bounded by the displayed bound since $|u_B|\ll1$. Fourier inversion gives the claimed leading term.

As $W(0)=0$, the zero mode costs
$O(T^{\theta-1}Y/T)$ after normalization, using $q\le 4Yh/n$ and (2). For $j\ne0,\ |j|B/T\le T^\delta$, the number of pairs $(q,j)$ at fixed $h,n$ is $O(T^{1+\delta}(h/n)L)$, by the divisor bound for a hyperbola. Their aggregate normalized error is $O(T^{\theta-1+2\delta}L)$. The remaining modes give arbitrarily small powers by the first bound and summation, since $B\ge T^{-\theta}$ and $q\le T^{10}$. The leading term is supported on $j>0$, $B\ll T$, so the cutoffs disappear. Set $m=jq$. The bracket in the resulting exponential sum is
\begin{equation*}\displayfit{Mixed19}{.905}{%
-\sum_{q\mid m}\lambda(q)(D-u_q)^i
   =C_i(D,m)-D^i\frac{\log(mP/H)}{L},
}\tag{5}\end{equation*}
using $\sum_{q\mid m}\Lambda(q)=\log m$.

The last term in (5) is smooth. Put $Q(t)=W(t)(1+\log t/L)$ on the positive axis, zero elsewhere. By Poisson summation
\begin{equation*}\displayfit{Mixed20}{.996}{%
\sum_m e(Pm/H) Q(m/X)
 =X\left({\bf1}_{H=1}\int Q+O_k((X/H)^{-k})\right)
}\end{equation*}
for $k\ge2$, since every nonzero dual frequency is separated from zero by at least $1/H$. Here $X/H=X_0/P\gg T^{1-\psi}$, $X/h=X_0/n$, so the error is $o(1)$ in total for large $k$. When $H=1$, $h\mid n$ and $D=-u_{n/h}$, giving the negative of (4) up to $O(1/L)$. This proves (3).

\Needspace{5\baselineskip}\section*{3. Only the Ramanujan average survives}

In the second line of (3) one may replace $e(Pm/H)$ by
\begin{equation*}\displayfit{Mixed21}{.905}{%
B_H(m)=\frac{c_H(m)}{\varphi(H)}
       =\frac1{\varphi(H)}\sum_{\substack{d\mid H\\d\mid m}}d\,\mu(H/d)
}\tag{6}\end{equation*}
with total error $O_A(L^{-A})$ for every fixed $A$. We include the details because the range $\psi$ near one is essential. The estimates use \href{https://arxiv.org/pdf/2611.34546v3#page=10}{the multiplicative large sieve and Siegel--Walfisz in Xu, Theorems 2.8--2.9}, and \href{https://arxiv.org/abs/2001.05114}{Pólya--Vinogradov for primitive characters}. Only their classical forms suffice. The first bound is a second moment over primitive characters of modulus at most $R$, with factor $R^2+N$ on the coefficient square sum for length $N$. The second gives arbitrary logarithmic savings for prime sums weighted by $\log p$ at nonprincipal primitive conductors at most a fixed power of the logarithm. The third bounds an interval sum by $O(\sqrt r\log(2r))$ at conductor $r>1$.

\Needspace{4\baselineskip}\subsection*{3.1. Separating the conductor}

For this section use $r$ for the conductor, unrelated to the mark. Let $\Delta=(m,H)$, $q=H/\Delta$, $m=\Delta m'$. Since $H$ is squarefree, $(m',q)=1$ is the full residual condition. Expand
\begin{equation*}\displayfit{Mixed22}{.996}{%
e(Pm'/q)=\frac1{\varphi(q)}
       \sum_{\chi\bmod q}\tau(\bar\chi)\chi(Pm').
}\end{equation*}
The principal term is $\mu(q)/\varphi(q)=B_H(m)$, also when $q=1$. Write $q=ar$ for a character induced by a primitive $\chi^*$ of conductor $r>1$. All the factors of $H=\Delta ar$ are pairwise coprime. The Chinese remainder theorem gives
$\tau(\bar\chi)=\mu(a)\bar\chi^*(a)\tau(\bar\chi^*)$, with $|\tau(\bar\chi^*)|=\sqrt r$. Remove $(m',a)=1$ by summing over $E\mid a$ with coefficient $\mu(E)$, writing $m'=Ej$. The remaining coprimality with $r$ is enforced by $\chi^*(j)$.

Fix $g,\Delta,a,E$ and $R\le r<2R$ dyadic, $R\ge2$. The coefficient outside the $P,j$ sums is bounded, before the $1/X_0$ normalization, by
\begin{equation*}\displayfit{Mixed23}{.905}{%
\frac{L^{O(1)}}{g\Delta a^2 R^{3/2}},
}\tag{7}\end{equation*}
from $1/h$, the Gauss sum, and $1/\varphi(ar)\ll L/(ar)$. The latter follows for instance from the Euler product bound for $\prod_{p\le T}(1-1/p)^{-1}$. Conditions that $g\Delta ar$ be squarefree and at most $T^\theta$ involve only fixed variables and $r$. The condition $(P,\Delta ar)=1$ is enforced by $1_{(P,\Delta a)=1}\chi^*(P)$. The coefficient $y_{gP}$ and this indicator are independent of $r$. In particular requiring $(P,g)=1$ is unnecessary. Powers of $D=u_{\Delta ar}-u_P$ split by the binomial theorem into bounded factors depending on $r$ or on $P$. The only remaining smooth weight is
\begin{equation*}\displayfit{Mixed24}{.996}{%
W\big(PEj/(arX_0)\big),\qquad Pj\asymp M:=aRT/E.
}\end{equation*}
The sums have $P\le T^\psi$ and $j\le Q_0:=4T^{1+\theta}$, since $ar\le T^\theta$. After fixing the variables above, we must estimate sums with character $\chi^*(Pj)$ and $j$-coefficient either $1$ or $A_k(\Delta E j)$.

For any positive integer $l$ the exact identity
\begin{equation*}\displayfit{Mixed25}{.905}{%
A_k(lj)=A_k(l)+\sum_{b\mid j}\big(\lambda(b)u_b^k+R_{k,l}(b)\big),
 \quad
 R_{k,l}(p^\nu)=u_p^{k+1}\big((\nu+v_p(l))^k-\nu^k\big)
}\tag{8}\end{equation*}
holds with $R_{k,l}$ zero off prime powers. It follows by splitting the sum of the first $v_p(l)+v_p(j)$ powers at $v_p(l)$. The correction is supported on powers of primes dividing $l$, at most $O(L^2)$ choices up to $Q_0$ for $l\le T^\theta$, each $O(1)$. This includes $k=1$, when the power difference is exactly $v_p(l)$. It vanishes identically for $l=1$.

\Needspace{4\baselineskip}\subsection*{3.2. Small conductors}

For $R<L^B$ and $r>1$, use (8) with $l=\Delta E$. In the constant term, $j\asymp M/P\gg T^{1-\psi}$ and an interval sum of $\chi^*(j)$ costs $O(r)$ by complete periods. In a divisor term write $j=bt$. Partition each variable into dyadic intervals. The length parameters of $b,t$ have product $\gg T^{1-\psi}$ on any contributing block. At least one exceeds $T^{(1-\psi)/3}$ for large $T$. For long $t$ use the same complete-period bound. For long $b$, the sparse term costs at most $O(L^2)$, and Siegel--Walfisz applies to the $\Lambda(b)$ term, with higher prime powers bounded trivially by $O(\sqrt{b_{\max}}L^2)$. It applies uniformly at the relevant endpoints because $\log b\asymp L$ and $2L^B\le(\log b)^{B+1}$ eventually. Partial summation inserts $u_b^k$ and $W$, whose total variations on the interval are bounded. The other variable is estimated trivially. For each character the $P,j$ sum thus costs $O_{A',B}(M L^{-A'})$ with any $A'$, allowing also for the dyadic blocks. This argument uses no cancellation in $y_{gP}$.

There are $O(R^2)$ characters. Multiplying by (7) costs at most
\begin{equation*}\displayfit{Mixed26}{.905}{%
\frac{T}{g\Delta a E}\, R^{3/2} L^{O(1)-A'} .
}\tag{9}\end{equation*}
Here and below the power in $O(1)$ is independent of $B,A'$. Constants can depend on both.

\Needspace{4\baselineskip}\subsection*{3.3. Large conductors}

Take $R\ge L^B$. For the ordinary divisor term of (8) use the identity
\begin{equation*}\displayfit{Mixed27}{.905}{%
\Lambda=2\mu_{\le\sqrt{Q_0}}*\log
   -\mu_{\le\sqrt{Q_0}}*\mu_{\le\sqrt{Q_0}}*{\bf1}*\log
   \quad\text{on }[1,Q_0],
}\tag{10}\end{equation*}
where ${\bf1}(n)=1$ and $*$ is Dirichlet convolution. Indeed the convolution square of the convolution unit minus $\mu_{\le\sqrt{Q_0}}*{\bf1}$ vanishes there because each factor is supported above $\sqrt{Q_0}$. Convolve that square with $\Lambda$ and use ${\bf1}*\Lambda=\log$. Expand $(\log b)^k$ by the multinomial theorem on the factors of $b$. Keep the sparse term of (8) separate.

The variables are now $P$ and at most five factors of $j$. Every coefficient is bounded by $L^{O(1)}$, and is of one of the following types.

\begin{itemize}
\item The $P$ coefficient is arbitrary, supported below $T^\psi$.
\item Each truncated Möbius coefficient is supported below $2T^{(1+\theta)/2}$.
\item A free variable has a fixed power of its logarithm, possibly zero.
\item In the sparse correction there is a factor $b$ supported on $O(L^2)$ elements.
\end{itemize}

Use dyadic intervals $[N_\ell,2N_\ell)$ for the individual factors including $P$, starting at 1. There is no hard joint cutoff $j\le Q_0$ to insert after using (10), because the support of $W$ already implies it. All individual variables can be truncated at $Q_0$. A block can contribute only when $\prod N_\ell\asymp M$ with absolute constants. Discard other blocks before separating $W$. Mellin inversion on the imaginary axis separates $W$ into factors of modulus one in $r$ and in each variable. The Mellin transform is rapidly decreasing. Thus the lengths, the groupings below, and the coefficients inside each character sum are independent of the specific conductor $r$. After extracting the factors bounded by (7), taking absolute values is legitimate. The remaining sum over primitive characters can be enlarged to all $R\le r<2R$. In particular no cutoff involving $r$ remains in a coefficient to which the large sieve is applied.

Fix $\eta>0$ such that
\begin{equation*}\displayfit{Mixed28}{.996}{%
4\eta<\min(1-\psi,\ 1-2\theta,\ 1-\theta).
}\end{equation*}
If a length $N_\ell>T^{1-2\eta}$, it must be a free or sparse variable. At Mellin frequency $t$ its character sum is
$\ll (1+|t|)L^{O(1)}\sqrt R$ by Pólya--Vinogradov and partial summation, or trivially by sparseness. The other variables cost $O(L^{O(1)} M/N_\ell)$. Summing over the $O(R^2)$ characters and integrating gives
\begin{equation*}\displayfit{Mixed29}{.996}{%
\ll L^{O(1)}M\sqrt R\,\frac{R^2}{N_\ell}
 \ll L^{O(1)}M\sqrt R\, T^{-2\eta}.
}\end{equation*}
The square root saving in Pólya--Vinogradov matters here.

Otherwise group the lengths into two products $U,V$, both at least $RT^\eta$ for sufficiently large $T$. If one length is already at least $RT^\eta$, take it alone. The remainder is $\gg M/T^{1-2\eta}\ge R T^{2\eta}$ up to a constant since $a/E\ge1$. If all lengths are smaller, take factors successively until their product first reaches $RT^\eta$. This product is below $R^2T^{2\eta}$, and the remainder is $\gg T^{1-2\eta}/R$, which exceeds $RT^\eta$ since $R\le T^\theta$. This proves the grouping even in the presence of unit factors.

Each group yields a Dirichlet polynomial of length $O(U)$ or $O(V)$, with coefficient square sum $O(U L^{O(1)})$ or $O(V L^{O(1)})$. Indeed the convolution coefficients are dominated by $L^{O(1)}\tau_s$ with fixed $s\le6$, and $\tau_s(n)^2\le\tau_{s^2}(n)$ by pairing the prime exponents into an $s$-by-$s$ array with prescribed row and column sums. Summing $\tau_{s^2}$ costs at most a fixed power of $L$ times the length by the harmonic series. Cauchy--Schwarz and the multiplicative large sieve bound the character sum of the absolute products by
\begin{equation*}\displayfit{Mixed30}{.996}{%
\begin{aligned}
 &L^{O(1)}\sqrt{UV(R^2+U)(R^2+V)}\\
 &\quad\ll L^{O(1)} M\sqrt R
 \left(R^{-1/2}+\sqrt{R/U}+\sqrt{R/V}+\sqrt{R^3/M}\right)\\
 &\quad\ll L^{O(1)} M\sqrt R\left(R^{-1/2}+T^{-\eta/2}\right).
 \end{aligned}
}\end{equation*}
The last term uses $M\ge RT$. These bounds are uniform in the Mellin frequency. Multiplying by (7), summing dyadic blocks and integrating gives at most
\begin{equation*}\displayfit{Mixed31}{.905}{%
\frac{T}{g\Delta a E}\,L^{O(1)}
       (L^{-B/2}+T^{-\eta/2}) .
}\tag{11}\end{equation*}
Finally $\sum_{g,\Delta,a\le T^\theta}\sum_{E\mid a}1/(g\Delta aE)\ll L^4$ by harmonic sums, and there are $O(L)$ choices of $R$. Take $B$ sufficiently large in (11), then $A'$ sufficiently large in (9). Division by $X_0$ proves (6) with the asserted total error. For $H=1$ the replacement is an identity from the outset.

\Needspace{5\baselineskip}\section*{4. Principal averages by finite differences}

The following calculation replaces residues of several interacting shifted poles. It only needs a prime number theorem with a sufficiently small remainder. In the estimates below we use the classical consequence of RH
$\sum_{q\le x}\Lambda(q)=x+O(\sqrt{x}\log^2(2x))$.

\Needspace{4\baselineskip}\subsection*{4.1. Two smoothed means}

For $k=1,2$, $X_0/T^\psi\le Z\le T^{1+\theta}$ and squarefree $l\le T^\theta$,
\begin{equation*}\displayfit{Mixed32}{.905}{%
\frac1Z\sum_{j\ge1}W(j/Z) A_k(lj)
 =P_{k,L}(u_Z)+\sum_{p\mid l} b_k(p)+O(T^{-c}),
}\tag{12}\end{equation*}
where $c>0$ depends only on the strict lengths, and
\begin{equation*}\displayfit{Mixed33}{.996}{%
P_{k,L}(t)=\frac{t^{k+1}}{k+1}+\sum_{a=0}^k O(1/L)t^a,\qquad
 b_k(p)=u_p^{k+1}
 \left(1+\sum_{\nu\ge1}\frac{(\nu+1)^k-\nu^k}{p^\nu}\right).
}\end{equation*}
The coefficients of $P_{k,L}$ are the same for every $Z,l$. This uniformity is important.

To prove (12), put $F(x)=x\sum_{m\ge1} W(mx)$ for $x>0$. Then $F(x)=1+O(x)$ by the mesh estimate for a compactly supported function of bounded variation. Also $F'(x)=\sum_m (tW(t))'|_{t=mx}=O(1)$ because the summand function has zero integral and bounded variation. We have $F(x)=0$ for $x\ge2$. Hence the mean for $l=1$, multiplied by $L^{k+1}$, equals
\begin{equation*}\displayfit{Mixed34}{.996}{%
\int_{1^-}^\infty \frac{(\log t)^k}{t} F(t/Z)\,d\Psi(t),
 \qquad \Psi(t)=\sum_{q\le t}\Lambda(q).
}\end{equation*}
Replacing $d\Psi(t)$ by $dt$ changes the expression by a constant independent of $Z$, up to $O(Z^{-1/2}\log^{k+3}(2Z))$. Indeed the constant is the convergent improper integral of $(\log t)^k/t$ against $d(\Psi(t)-t)$ from 1. For the difference insert $F(t/Z)-1$ and integrate by parts. Up to $2Z$, the derivative of the resulting weight is $O(\log^k(2t)/(Zt))$. Above $2Z$ it is $O(\log^k(2t)/t^2)$. The stated error follows from the RH bound, with no endpoint contribution at $1$ since $k\ge1$. The ordinary integral is
\begin{equation*}\displayfit{Mixed35}{.996}{%
\frac{(\log Z)^{k+1}}{k+1}
 +\int_0^2 \frac{(\log Z+\log x)^k}{x}
       (F(x)-1_{x\le1})\,dx + O_k(1/Z).
}\end{equation*}
Extending the lower limit $1/Z$ to zero costs $O_k(1/Z)$ by $F(x)-1=O(x)$. The integral is a polynomial of degree at most $k$ in $\log Z$, proving the assertion for $l=1$.

For general squarefree $l$, (8) adds $A_k(l)F(1/Z)$ and
$\sum_{p\mid l}\sum_{\nu\ge1}R_{k,l}(p^\nu)F(p^\nu/Z)/p^\nu$.
Replacing these $F$'s by 1 costs $O(L^{O(1)}/Z)$. For $p^\nu\le Z$ use the mesh estimate and count $O(L^2)$ terms. Above $Z$, sum a polynomial times a geometric tail starting at $\nu=\lfloor\log Z/\log p\rfloor+1$. The resulting terms are the displayed $b_k(p)$. This proves (12), for example with $c=(1-\psi)/4$ for all sufficiently large $T$. The unweighted mean of $1$ itself is $1+O(1/Z)$.

\Needspace{4\baselineskip}\subsection*{4.2. The prime-divisor table}

Fix $g,P$, put $u=u_P,\ \xi=1-u,\ v=u_H$, and hence $D=v-u$. Define
\begin{equation*}\displayfit{Mixed36}{.996}{%
\Delta_H Q(\xi)=\sum_{d\mid H}\mu(H/d)Q(\xi+u_d).
}\end{equation*}
For squarefree $H$ this is the product over $p\mid H$ of the commuting operators $Q(t)\mapsto Q(t+u_p)-Q(t)$. In particular it kills polynomials of degree below $\omega(H)$. By (6) and (12),
\begin{equation*}\displayfit{Mixed37}{.905}{%
\begin{aligned}
 \frac{\mu(H)}X \sum_m B_H(m)W(m/X) A_k(m)
 &=\frac1{\varphi(H)}
   \left[\Delta_H P_{k,L}(\xi)-1_{H=p} b_k(p)
        +O(\tau(H)T^{-c})\right].
 \end{aligned}
}\tag{13}\end{equation*}
Indeed write $m=dj$ and use $Z=X/d$. Then $u_Z=\xi+u_{H/d}$, so after the substitution $d\mapsto H/d$ the outer $\mu(H)$ gives precisely $\Delta_H$. The additive term $\sum_{p\mid d} b_k(p)$ has zero alternating sum except when $H$ is a single prime, in which case the outer sign is negative. The same calculation with 1 in place of $A_k(m)$ gives $1_{H=1}$ up to $O(\tau(H)T^{-c}/\varphi(H))$.

The remainders are summable since $\sum_{H\le T^\theta}\tau(H)/\varphi(H)\ll L^3$, (2) holds, $g$ ranges over at most $2^{\omega(n)}$ choices, and $X/(X_0h)=1/n$. Lower terms in $P_{k,L}$ cost $O(L^{-1}\prod_{p\mid H}u_p)$ inside the brackets of (13) for $\omega(H)\le k+1$, by iterated integration of the derivative or the binomial theorem. They vanish for larger $H$. Here the bound on $\omega(H)$, rather than a bound on $H$ itself, is intended. Replacing $b_k(p)$ by $u_p^{k+1}$ costs $O(u_p^{k+1}/p)=O(u_p/L)$, since $(\log p)^k/p$ is bounded. The sum of these errors is $O(1/L)$, using
$\sum_{p\le T^\theta}u_p/(p-1)\ll1$.

For the signed brackets $C_i$ the main term of
$\mu(H)X^{-1}\sum_m B_H(m)W(m/X)C_i(D,m)$
is $\prod_{p\mid H}u_p/(p-1)$ times the following table. The empty product equals one.

\begin{center}\renewcommand\arraystretch{1.22}\begin{tabular}{ccc}\toprule
$\omega(H)$ & $i=1$ & $i=2$\\
\midrule
0 & $1/2-u-u^2/2$ & $u^2+u^3/3-1/3$\\
1 & $1-u-v/2$ & $u^2-1+v-v^2/3$\\
2 & $1$ & $v-2$\\
3 & $0$ & $-2$\\
$\ge4$ & $0$ & $0$\\
\bottomrule\end{tabular}\end{center}

For example, for one prime the finite differences after subtracting $b_k$ and dividing by $v$ are $\xi-v/2$ and $\xi^2+\xi v-2v^2/3$ for $k=1,2$. Combining them as $2(v-u)A_1-A_2$ yields the second entry. For two primes, after dividing by the product of their log coordinates the two differences are $1$ and $2\xi+v$. The third difference of $t^3/3$ is twice the product of the three increments. The zero-prime row includes $-D^{i+1}$.

\Needspace{5\baselineskip}\section*{5. From the table to (1)}

For general coefficients (2), (3) and the table first imply the useful estimate
\begin{equation*}\displayfit{Mixed38}{.905}{%
|\mathcal E_T(F_{i,f,r}\overline A)|
 \ll \sum_n |y_n|/n+o(1).
}\tag{14}\end{equation*}
The first line of (3) is bounded this way since $\sum_{q\mid P}\lambda(q)=u_P$. In the other line take absolute values only after (6) and (13), and use the bounded prime mass $\sum u_p/(p-1)$ at most three times. All error estimates used above are uniform under fixed bounds in (2).

Now take the squarefree word of Section 1. Its common divisor $g$ corresponds exactly to the selected subset $S$, with $\mu(g)=(-1)^{|S|}$ and $u_g=s$. For $H=1$ the forward prime term in (3) adds $u^2-V$ to the first column and $-u^3+2uV-U$ to the second, multiplied by the value of the mollifier at $g$ including its mark. Thus the terms in $f(s)$ are as asserted. In the principal sum the remaining coefficient is
$\mu(g)f(s+v)w_r(gH)$, since $\mu(H)$ has already entered the table. For $r>0$, $w_r(gH)=w_r(g)+\sum_{p\mid H}u_p^r$.

The prime measures $\sum_{p\le e^{cL}}u_p\,\delta_{u_p}/p$ converge weakly to Lebesgue measure on $[0,c]$ for fixed $c>0$, by partial summation from the prime number theorem. The same holds with $p-1$ in the denominator since the mass difference is $O(1/L)$. The largest atom is $O(1/L)$, so tuples with any equal primes among the fixed number of variables have mass $o(1)$. This also permits omission of the restrictions $(H,n)=1$ after integration. Products of the measures converge on bounded functions continuous almost everywhere, including the present integrands with their hyperplane boundaries. A selected sum with no variables is held fixed at zero, so the corresponding trace $f(0)$ is literal. Symmetry gives a factor $1/d!$ for the word and $1/j!$ for the $j=\omega(H)$ extra primes.

For $j=1,2,3$ push forward the extra Lebesgue variables $t_\ell\ge0$ by $v=\sum t_\ell$. Their unmarked density, including $1/j!$, is $v^{j-1}/(j!(j-1)!)$. Multiplying by $\sum t_\ell^r$ changes it to $r!v^{r+j-1}/((j-1)!(r+j-1)!)$, by a simplex integral. Thus the unmarked weights of rows $1,2,3$ are $1,v/2,v^2/12$, and the extra marked weights are
\begin{equation*}\displayfit{Mixed39}{.996}{%
v^r,\qquad \frac{v^{r+1}}{r+1},\qquad
          \frac{v^{r+2}}{2(r+1)(r+2)} .
}\end{equation*}
Their dot products with the two columns of the table give $1-u,\ u^2-1$ in the unmarked case, and the two polynomials in the $I_k$ formulas of Section 1 in the extra marked case. Integration against $f(s+v)$ proves (1).

A product of finitely many letters is reduced by symmetrization. For two degrees $d_1,d_2$ the squarefree kernel for the product is the sum over choices of the first $d_1$ indices from the $d_1+d_2$ variables of the product of the two kernels. Repetitions contribute $o(1)$ by (14). Indeed all coefficients are bounded because the number of assignments of a fixed number of prime slots is bounded. The absolute mass $\sum |y_n|/n$ of repeated assignments is bounded by a constant times $\sum_p u_p^2/p^2=O(L^{-2})$ times bounded first powers of the prime masses. This last argument uses strict total length $\psi<1$ and requires no detector Gram estimate.

This proof also permits replacing $L=\log(T/2\pi)$ everywhere by $\log T$. With the latter convention $u_{X_0}=1+O(1/L)$ replaces 1 in the smooth cancellation and in $\xi$ in (13), changing integrated main terms by $O(1/L)$. Strict supports leave room to enlarge each exponent slightly. Polynomial endpoint calculations take the height limit first and then $\theta\uparrow1/2,\ \psi\uparrow1$.

\clearpage
\Needspace{5\baselineskip}\section*{6. Two-sided height normalization}

This optional transfer uses the smooth-taper Gram bound. Sections 1--5 are independent of it. Let $h$ be a real Schwartz function on $\mathbb R$, $h(x)=O(x^2)$ at zero, $\int h>0$, as in the public proof. Replace $W(\gamma/T)$ by $h(\gamma/T)$ on both signs of the ordinate and divide additionally by $\int h$. For smooth tapers the limits for mixed moments and Gram entries are unchanged.

To match the Lean convention exactly, denote its height by $U$ and its profile by $w$. In this section set $T=2\pi U$ and $h(x)=w(2\pi x)$. Then $X_0=U$, $L=\log U$, $h(\gamma/T)=w(\gamma/U)$, and
\begin{equation*}\displayfit{Mixed40}{.996}{%
X_0 L \int_{\mathbb R} h(x)\,dx =
 \frac{U\log U}{2\pi}\int_{\mathbb R} w(x)\,dx .
}\end{equation*}
Lean treats the real pairing for polynomial tapers at $\theta=\psi/2<1/2$. The strict-length limit is taken before passing to the endpoint in the constants. This is also the order of limits used in the joint inequality.

Indeed any fixed smooth weight compactly supported away from zero on the positive half-line is allowed in the preceding proof by changing the fixed support constants. The main term then has a factor equal to the integral of that weight by linearity. Negative heights give the conjugate limit, real for real data. For the tails use the uniform estimates
\begin{equation*}\displayfit{Mixed41}{.905}{%
\sum_{0<\gamma\le X}|F_{i,f,r}(\rho)|^2\ll XL,\qquad
 \sum_{0<\gamma\le X}|A(\rho)|^2\ll XL,\qquad T\le X\le T^2.
}\tag{15}\end{equation*}
The second follows from \href{https://arxiv.org/pdf/2611.34546v3#page=8}{Xu, Lemma 2.5}. Its diagonal is bounded by (2). In the off-diagonal use $2|ab|\le|a|^2+|b|^2$ and $\sum_{q\mid n}\Lambda(q)=\log n,\ \sum_{q\le X}\Lambda(q)/q\ll\log X$. Its error is $O(T^\psi L^3)$.

For the first estimate use the unsmoothed \href{https://arxiv.org/pdf/2003.09368#page=4}{Heap--Li--Zhao twisted second moment, Theorem 2, (7)--(9)} with the coefficient polarization and convergent Euler-product majorants of the separate \hyperlink{Gram}{Gram proof}. The coefficient vectors, inversion lines and scale $L$ remain fixed. Pad to length $X^{\theta'}$ with fixed $\theta<\theta'<1/2$, and take scaled shift circles small enough for $X\le T^2$. The only change in those estimates is to integrate the absolute height factors over $0<t<X$. They satisfy, for fixed small $c>0$,
\begin{equation*}\displayfit{Mixed42}{.996}{%
\int_0^X (1+|\log(t/(2\pi))|/L)
 \big((t/(2\pi))^{c/L}+(t/(2\pi))^{-c/L}\big)\,dt\ll_c X
}\end{equation*}
by scaling $t$ by $X$. The unnormalized shift derivative in the arithmetic main terms costs $O(L)$, and the scaled detector derivatives cost bounded factors by Cauchy on fixed circles. This proves (15).

By Cauchy--Schwarz the part below $|\gamma|=\epsilon T$ costs $O(\epsilon^2)$ after normalization, using $X=T$ in (15). From $\epsilon^{-1}T$ to $T^2$ dyadic summation of (15) with Schwartz decay costs $O_B(\epsilon^B)$ for any fixed $B$. One may use the endpoint $X=T^2$ for a final partial block. Above $T^2$, polynomial bounds on fixed zeta derivatives from Euler--Maclaurin and the trivial bounds for both Dirichlet polynomials suffice by another dyadic summation and Schwartz decay. Smooth truncation on $\epsilon\le |x|\le\epsilon^{-1}$ and passage to the limit prove the transfer.
\clearpage
\renewcommand{\runninghead}{Detector Gram matrix}
\hypertarget{Gram}{}\pdfbookmark[0]{The Gram matrix for two derivative orders}{outlineGram}
{\sffamily\bfseries\small\color{accent}SUPPORTING NOTE 2\par}
{\fontsize{19}{22}\selectfont\color{ink}\bfseries The Gram matrix for two derivative orders\par}\vspace{3pt}
Independent audit of the 22 rows. All zeros in the sums are counted with multiplicity. This note treats detector against detector, including the two different derivative orders in either order. The \hyperlink{Mixed}{long detector--word calculation} is separate.

\Needspace{5\baselineskip}\section*{Statement and normalization}

Assume RH. Write $L=\log(T/(2\pi))$, $u_n=\log n/L$. Fix $0<\theta<1/2$ and real $f,g\in C_c^\infty(\mathbb R)$ supported below $\theta$. Put
\begin{equation*}\displayfit{Gram1}{.996}{%
w_0(n)=1,\qquad w_r(n)=\sum_{p\mid n}u_p^r\quad(r\ge 1),
 \qquad Q_{r,f}(s)=\sum_n\mu(n)w_r(n)f(u_n)n^{-s}.
}\end{equation*}
Here $r,s$ used as mark indices below are nonnegative integers. The extension to negative arguments of $f,g$ is immaterial. For a fixed nonnegative smooth nonzero $W$ supported in $(1,2)$ take the weighted sum over positive ordinates with weights $W(\gamma/T)$ and divide by $(TL/(2\pi))\int W$. Denote this operation by $E_T$. The Riemann--von Mangoldt formula changes this denominator to the weighted zero count with a relative $O(1/L)$ change.

Define $F_{i,r,f}=L^{-i}\zeta^{(i)}(\rho)Q_{r,f}(\rho)$. For fixed nonnegative $i,j$ the following formula holds, in particular for $i,j\in\{1,2\}$.
\begin{equation*}\displayfit{Gram2}{.905}{%
\begin{gathered}E_T F_{i,r,f}\overline{F_{j,s,g}}
 = [\partial_a^i\partial_b^j]_{a=b=0}
 \iint_{(10),(10)} \widehat f(z)\widehat g(w)\,
 K_{rs}(a,b;z,w)\,\frac{dz\,dw}{(2\pi i)^2} + O(1/L),
 \\ \widehat f(z)=\int_{\mathbb R} f(v)e^{zv}\,dv.\end{gathered}
}\tag{1}\end{equation*}
The constant can depend on the fixed functions, indices and strict length. It need not be uniform along a sequence approaching an endpoint.

Here is one formula for $K$ avoiding any division of bivariate jets. For $d=0,1$ use the node lists $E_0=(-a,b)$ and $E_1=(-a,b,-t)$. For $x\in E_d$ let $U=E_d\setminus\{x\}$ remove that one occurrence. Compute at distinct nodes first. Put
\begin{equation*}\displayfit{Gram3}{.996}{%
\begin{gathered}M_0=N_0=1,\quad
 M_r=(r-1)!\big((z+w)^{-r}-(z+x)^{-r}\big),\\ N_s=(s-1)!\left((z+w)^{-s}+d w^{-s}-\sum_{u\in U}(w-u)^{-s}\right)\end{gathered}
}\end{equation*}
where the two nonconstant formulas apply only for positive indices. Set
\begin{equation*}\displayfit{Gram4}{.996}{%
D_x=M_rN_s+\mathbf 1_{rs>0}\frac{(r+s-1)!}{(z+w)^{r+s}}.
}\end{equation*}
Omit the second summand when either index is zero. Define
\begin{equation*}\displayfit{Gram5}{.905}{%
P_d(a,b,t;z,w;r,s)=\frac{zw}{z+w}\sum_{x\in E_d}
 \frac{ e^{x-b}x^d(1+x/z)\prod_{u\in U}(1-u/w)}{\prod_{u\in U}(x-u)}
 D_x .
}\tag{2}\end{equation*}
Then
\begin{equation*}\displayfit{Gram6}{.905}{%
K_{rs}=P_0(a,b,0;z,w;r,s)+
 \partial_t\big(P_1(a,b,t;z,w;r,s)+P_1(b,a,t;w,z;s,r)\big)_{t=0}.
}\tag{3}\end{equation*}
In (2) replace $\prod_{u\in U}(1-u/w)$ by $\prod_{u\in E_d}(1-u/w)/(1-x/w)$, and $\sum_{u\in U}(w-u)^{-s}$ by $\sum_{u\in E_d}(w-u)^{-s}-(w-x)^{-s}$. The numerator is now the value of a single analytic function of $x$ and all the nodes near zero. The sum is a divided difference, equal to the contour integral of that function divided by $\prod_{u\in E_d}(x-u)$ over $|x|=1$ with measure $dx/(2\pi i)$. This proves joint holomorphy at all colliding nodes, including the evaluation in (3).

\Needspace{5\baselineskip}\section*{Two ways to obtain the shifted terms}

For $i,j\in\{1,2\}$ the \hyperlink{Poisson}{direct Poisson proof} gives the same principal terms and an independent proof of (1). These are all the orders used by the certificate. For the shorter literature proof, the following checks address the precise published hypotheses.

\Needspace{4\baselineskip}\subsection*{Literature route}

Use Heap, Li and Zhao, \href{https://pure.mpg.de/rest/items/item_3368312_4/component/file_3451014/content#page=17}{\emph{Lower bounds for discrete negative moments of the Riemann zeta function}, Algebra \& Number Theory 16 (2022), Theorem 5, p. 1605}, with (5), (6) and (24), \href{https://doi.org/10.2140/ant.2022.16.1589}{DOI}. The equivalent version is \href{https://arxiv.org/pdf/2003.09368#page=3}{arXiv:2003.09368, Theorem 2, (5)--(9)}. The published Theorem 4 uses a separate smoothed representation that is unnecessary here.

Three details of applicability deserve explicit treatment.

\begin{itemize}
\item \textbf{Multiplicity.} The paper's introduction discusses simple zeros for negative moments. Its twisted second moment is declared unconditional on p. 1593. The contour on p. 1607 has $\zeta'/\zeta$ and the remaining shifted factors are analytic at every zero in the contour. The residue at an order $m$ zero is $m$ times their value, with no division by $\zeta'(\rho)$. The argument after this identity concerns integrals and arithmetic sums. RH is used here to identify $1-\rho=\bar\rho$.
\item \textbf{Uniform coefficient bound, including the first coefficient.} In arXiv Theorem 2 take $r_{\rm HLZ}=1$ and the constant polynomial $(\log n)^0=1$ at all $n$. The arXiv statement imposes no strict positivity on this exponent. The published version calls the exponent positive. Its divisor-type bound has the usual large-$n$ meaning with a bounded first coefficient, equivalently using $1+\log n$. If imposed literally with $(\log 1)^C=0$ for $C>0$ at every $n$, the simultaneous submultiplicative bound with $m=1$ would force the entire polynomial to vanish. At $n\ge 2$ one even has $5\le 8\log 2\le \tau_8(n)\log n$, so the issue for bounded coefficients concerns only $n=1$. The bounded case can also be read directly from the proof. Lemma 7 allows zero logarithmic exponents. On pp. 1612--13 the coefficient estimates are sums of divisor bounds with harmonic weights. For $|c(n)|\le 5$ the required bounds in \S{}\S{}5--6 follow from
\end{itemize}
\begin{equation*}\displayfit{Gram7}{.996}{%
\sum_{n\le y}|c(n)|/n\le 5(1+\log y),\qquad
  (\tau_4*|c|)(m)\le 5\tau_5(m),\qquad
  |c(q)|\le 5q^\epsilon.
}\end{equation*}
In \S{}5 the bound for $A(s,r)$ uses submultiplicativity and the first of these estimates. In \S{}6 the coefficient majorants after separation are divisor powers times powers of $\log T$, valid also for $n=1$. In particular the final large-sieve estimate on p. 1623 only requires $g_j(m)\ll \tau_R(m)\tau_R(d)(\log T)^{C'}$. No saving from any factor $\log 1$ is used. These observations justify the bounded-coefficient specialization independently of the endpoint notation for $\log n$.
\begin{itemize}
\item \textbf{Polarization and length.} On the support $w_r(n)\le u_n^r$ for $r\ge 1$, so all coefficient vectors in (1) are bounded uniformly. At an upper height $X\in[T,2T]$, take the theorem length $X^{\theta'}$ for a fixed $\theta<\theta'<1/2$. Pad the desired vectors with zeros. For each bounded vector $v$ needed in polarization apply the theorem to $4+\epsilon v$, $4-\epsilon v$ and $4$ on that initial segment, where $\epsilon>0$ is fixed so that $|\epsilon v(n)|\le 1$. The modulus is in $[3,5]$. Hence even $|c(mn)|\le |c(m)c(n)|$ holds on extension by zero, since $5\le 3^2$. The second difference divided by $2\epsilon^2$ yields the quadratic form at $v$. For the ordered form $B$ linear in its first vector, $4B(x,y)=Q(x+y)-Q(x-y)+iQ(x+iy)-iQ(x-iy)$ with $Q(v)=B(v,v)$. This identity needs no Hermitian assumption. All constants are uniform in $X,T$ with the chosen fixed bounds. The published estimates for the two error ranges are Propositions 10 and 11, p. 1615, with the logarithmic cutoff chosen there. The shift bounds are uniform on fixed sufficiently small scaled circles, as in \S{}\S{}4.1--4.2, where Cauchy differentiation is explicitly used.
\end{itemize}

The typeset reflected term is $\overline{\mathcal I(\bar\beta,\bar\alpha,X)}$. With the coefficient $c(gh)\overline{c(gk)}$ in (24) this gives $x(gk)\overline{y(gh)}$ after polarization. The other two terms use $x(gh)\overline{y(gk)}$. Complex conjugation reverses the bars on the shifts in the reflected formula. All arithmetic data in this application are real. This gives precisely the second ordering in (3). One cannot get this ordering by merely interchanging $a,b$ while leaving $z,w,r,s$ fixed.

\Needspace{5\baselineskip}\section*{From the shifted formula to a convergent Euler product}

Take $\alpha=a/L,\ \beta=b/L$, and auxiliary shift $\gamma_{\rm HLZ}=t/L$. Use sufficiently small fixed positive distinct radii $|t|<|a|<|b|<1/30$ on the three circles, and the same circles with $a,b$ interchanged in the reflection. The theorem's remainder $O_A(TL^{-A})$ survives partial summation against $W(X/T)$ by bounded variation, giving $O_A(L^{-A-1})$ after normalization. Here $L$ and the desired coefficients stay fixed through partial summation. The zero-padding and backgrounds cancel separately at each $X$. If an upper endpoint avoiding zeros is used in the contour proof, moving by $O(1)$ costs $O(T^{1/2+\theta'+\epsilon})$ in the zero sum by convexity, the trivial polynomial bound under RH and $O(\log T)$ nearby zeros. This is absorbed for fixed $\theta'<1/2$. The main integrals can be moved by the same amount with a power of $\log T$ loss for the squarefree vectors after polarization, using the estimates below and keeping these vectors fixed.

The factor $\log(y/(2\pi))/L$ in the height integral for $\mathcal J$ equals $1+O(1/L)$ on $T\le y\le 2T$. In $\mathcal I$, $\partial_{\gamma_{\rm HLZ}}=L\partial_t$ cancels the same normalization. The terms for $\mathcal J$ are indexed by the two choices of $x$ in $E_0$. For $\mathcal I$ use the three choices in $E_1$. The singleton right shift is $x/L$ and the left shifts are $-u/L$ for $u\in U$. Thus the three choices $b,-a,-t$ in (24) give exactly its displayed ordering. The height power is
\begin{equation*}\displayfit{Gram8}{.996}{%
(y/(2\pi))^{(x-b)/L}=e^{x-b}+O(1/L)
}\end{equation*}
uniformly on these circles. Cauchy's formula in $t$ applies to each term separately on $|t|$ as chosen. In its interior $t$ cannot collide with $a$ or $-b$, and a reciprocal zeta at its pole extends by zero. For the $a,b$ derivatives use Cauchy on the original finite zero sum, analytic in the full bidisc. Only boundary estimates for the main terms and the remainder are needed.

Insert $f(v)=\int_{(10)}\widehat f(z)e^{-zv}\,dz/(2\pi i)$ and similarly for $g$. The vertical transforms have arbitrarily rapid decay, by integration by parts. Outside the original support the inversions vanish, so the two coefficient indices may be summed over all integers. The products below converge absolutely after taking the bare scalar zeta quotient outside the sum, justifying this extension by Fubini. Work in the finite algebra with $\epsilon^2=\delta^2=0$. Tag the left and right coefficients at each prime $p$ by $A_p=1+\epsilon u_p^r$, $B_p=1+\delta u_p^s$ when the corresponding mark is present. When absent, set the variable to zero and take the constant coefficient on that side. Squarefreeness makes the coefficient of the chosen monomial in the global product the desired pair of marks.

For each $x$ in either list the bare scalar is
\begin{equation*}\displayfit{Gram9}{.996}{%
G_x=\frac{\prod_{u\in U}\zeta(1+(x-u)/L)}{\zeta(1+x/L)^d}.
}\end{equation*}
This is a meromorphic identity. Its factors are never expanded as global Euler products at arguments to the left of the line of absolute convergence. In the remaining arithmetic sum the indices are $gh,gk$ with $(h,k)=1$. The nonzero Möbius weights force $g,h,k$ to be pairwise coprime and squarefree. The choices $p\mid h$, $p\mid k$, $p\mid g$ give the three corrections in the local factor
\begin{equation*}\displayfit{Gram10}{.905}{%
D_p=1-p^{-1-(z+x)/L}A_p-p^{-1-w/L}C_p B_p
          +p^{-1-(z+w)/L}A_p B_p.
}\tag{4}\end{equation*}
For $d=0$, $C_p=p^{u/L}$ for the sole $u\in U$. For $d=1$ write $U=(u,v)$ and $S=p^{-1-x/L}$. The convolution in HLZ (6) has local generating function
\begin{equation*}\displayfit{Gram11}{.996}{%
F(S)=\frac{1-S}{(1-p^{u/L}S)(1-p^{v/L}S)}.
}\end{equation*}
The ratio in (24) for $p\parallel k$ is exactly
\begin{equation*}\displayfit{Gram12}{.996}{%
C_p=\frac{F(S)-1}{SF(S)}
 =\frac{p^{u/L}+p^{v/L}-1-p^{(u+v)/L}S}{1-S}.
}\end{equation*}
In particular $C_p$ is $\sum_{u\in U}p^{u/L}-d$ up to a term $O(p^{-1+1/L})$ uniformly. Each nonconstant term of (4) is bounded by $O((1+u_p^{r+s})p^{-1-9/L})$ in the coefficient norm for fixed large $L$. This proves the asserted absolute convergence.

\Needspace{5\baselineskip}\section*{Uniform error including prime marks}

Let $\zeta_p(v)=(1-p^{-1-v/L})^{-1}$ and set
\begin{equation*}\displayfit{Gram13}{.996}{%
Z_p=\frac{\zeta_p(z+w)\zeta_p(w)^d}
 {\zeta_p(z+x)\prod_{u\in U}\zeta_p(w-u)}.
}\end{equation*}
Write $q_v=p^{-1-v/L}$. The tagged first-degree terms of (4), using the first approximation to $C_p$, are
\begin{equation*}\displayfit{Gram14}{.996}{%
R_p=\epsilon u_p^r(q_{z+w}-q_{z+x})
 +\delta u_p^s\left(q_{z+w}+d q_w-\sum_{u\in U}q_{w-u}\right)
 +\epsilon\delta u_p^{r+s}q_{z+w}.
}\end{equation*}
Set absent tags to zero as above. Locally factor
\begin{equation*}\displayfit{Gram15}{.996}{%
D_p=Z_p\exp(R_p)H_p .
}\end{equation*}
This uses no division by $D_p$ and no logarithm of a potentially vanishing factor. We give bounds in the sum of absolute values of the four coefficients. Uniformly for $\Re z=\Re w=10$ and the specified shift circles,
\begin{equation*}\displayfit{Gram16}{.905}{%
H_p=1+O\left(\frac{(1+\log p)^{r+s+1}}{p^{3/2}}
             \min\left(1,\frac{1+|z|+|w|}{L}\right)\right).
}\tag{5}\end{equation*}
For the bound without the small factor, expand the finite rational expression for $D_p Z_p^{-1}\exp(-R_p)$ through degree one in $p^{-1}$, holding the exponentials $p^{v/L}$ fixed. The linear terms cancel by construction. More explicitly the denominators can be cleared by $1-S$ when $d=1$ and by $\prod_{v=z+x,w-u}(1-q_v)$, listing each $u$ once. They are uniformly bounded away from zero. The numerator after subtracting one is a finite sum with at least two factors of $p^{-1}$, each exponential bounded by $p^{O(1/L)}$, and tag degree at most $r+s$ in $u_p$. For the second bound scale $a,b,t,z,w$ and each occurrence of $u_p$ in a tag by a common $\lambda\in[0,1]$. At $\lambda=0$ the untagged $D_p$ and $Z_p$ both equal $1-1/p$, the tags vanish, and $H_p=1$. Differentiating that cleared expression and its bounded denominators costs at most a factor $O((1+|z|+|w|)(1+\log p)/L)$ relative to the preceding termwise majorant. A differentiated positive tag power supplies at least one factor $1/L$. Integrating in $\lambda$ proves (5). Summability and the elementary product bound now give $\prod H_p=1+O((1+|z|+|w|)/L)$.

No quantitative prime number theorem is needed. For $j\ge 1$ and $\Re v\ge 9$,
\begin{equation*}\displayfit{Gram17}{.905}{%
\sum_p q_v u_p^j
 =(-1)^j L^{-j}(\log\zeta)^{(j)}(1+v/L)+O_j(L^{-j})
 =\frac{(j-1)!}{v^j}+O_j((1+|v|)/L).
}\tag{6}\end{equation*}
Indeed the prime powers of exponent at least two are absolutely bounded after removing $L^{-j}$. For $|v|$ at most a sufficiently small fixed multiple of $L$ use the analytic logarithm of $h\zeta(1+h)$ at $h=0$. For larger $|v|$ bound the prime sum by the corresponding sum at $v=9$. This also bounds every tag sum separately by a constant. Since the nilpotent exponential is a polynomial, extracting the desired monomial in $\exp(\sum R_p)$ yields $D_x$ in (2) up to $O((1+|z|+|w|)/L)$. In particular the same-prime contribution has coefficient $(r+s-1)!$ with a plus sign.

For $\Re v\ge 9$ the two uniform estimates needed for the untagged factors are
\begin{equation*}\displayfit{Gram18}{.996}{%
L^{-1}\zeta(1+v/L)=v^{-1}+O((1+|v|)/L),\qquad
 L/\zeta(1+v/L)=v+O((1+|v|)^3/L).
}\end{equation*}
For small $|v|/L$ use Laurent series. Otherwise absolute convergence gives bounds $O(1)$ and $O(L^2)$ for the respective left sides, sufficient for the stated errors. For the separated small shifts of $G_x$ the same estimates hold by Laurent expansion. There are equally many zeta and reciprocal zeta factors in $G_x\prod Z_p$, so the $L$ powers cancel. Consequently
\begin{equation*}\displayfit{Gram19}{.996}{%
G_x\prod Z_p
 =\frac{x^d(z+x)\prod_{u\in U}(w-u)}
 {w^d(z+w)\prod_{u\in U}(x-u)}
 +O\big((1+|z|+|w|)^{12}/L\big).
}\end{equation*}
The exponent 12 is more than sufficient since there are at most three reciprocal factors depending on $z,w$ and the scaled direct factors are bounded. Combining these estimates with (5), (6) and the height powers gives (2) with error $O((1+|z|+|w|)^{16}/L)$ on the circles before inversion. Rapid decay makes the integrated error $O(1/L)$. Cauchy on the fixed scaled circles preserves this order. This proves (1).

\Needspace{5\baselineskip}\section*{Polynomial endpoint and finite calculation}

Write $X=1/z$, $Y=1/w$, $Z=1/(z+w)$. The coefficient in (3) uses only finitely many monomials $zwZ X^kY^\ell Z^u$ with $k,\ell,u\ge 0$ as shown below. By the integral for $(z+w)^{-1-u}$ and the inversion formulas these pair with
\begin{equation*}\displayfit{Gram20}{.905}{%
\int_0^\theta \frac{v^u}{u!}D^{1-k}f(v)D^{1-\ell}g(v)\,dv,
 \qquad D=-\frac{d}{dv},\quad D^{-1}f(v)=\int_v^\theta f(q)\,dq .
}\tag{7}\end{equation*}
Each form is continuous on $H^1(0,\theta)$ with vanishing trace at $\theta$. Smooth tapers vanishing in a neighborhood of $\theta$ are dense there by cutting off at $\theta$ and smoothing after extension across zero. For instance the cutoff derivative on an interval of length $\varepsilon$ has $L^2$ cost bounded by a constant times $\|f'\|_{L^2(\theta-\varepsilon,\theta)}$ by Cauchy--Schwarz and $f(\theta)=0$. Thus the polynomial tapers $f_m(v)=(1-v/\theta)^m$ for $m\ge 1$ are available in the closure of the limiting forms. No height asymptotic at the exact endpoint or for a nonsmooth taper is necessary. For $f_m,f_n$ the value of (7) is the elementary beta integral
\begin{equation*}\displayfit{Gram21}{.905}{%
C_{mn}(k,\ell,u)=
 \theta^{k+\ell+u-1}
 \frac{m!\,n!\,(A+B)!}{A!\,B!\,(A+B+u+1)!},
 \qquad A=m+k-1,\quad B=n+\ell-1.
}\tag{8}\end{equation*}
It extends continuously to $\theta=1/2$.

Here are explicit integer sums to reproduce the coefficients of (2)--(3). They provide an alternative to regularizing by $ab(a+b)$, truncating bivariate jets and dividing back. In the mark factors build triples $(\xi,\eta,u)$ with scalar $c_0$ as follows. The left choices $(\xi,u_1,c_1)$ are $(0,0,1)$ for no mark, or $(0,r,(r-1)!)$ and $(r,0,-(r-1)!)$. The right choices $(\eta,u_2,c_2)$ are $(0,0,1)$ for no mark, or $(0,s,(s-1)!)$ and $(s,0,(s-1)!)$. Pair every left choice with every right choice by $u=u_1+u_2$, $c_0=c_1c_2$. For two positive marks also include $(0,0,r+s)$ with scalar $(r+s-1)!$.

For each choice the summand in (2), excluding $zwZ$, the denominator, the scalar and $x^d e^{x-b}X^\xi Y^\eta Z^u$, contains $(1+xX)^{1-\xi}$ and the right factor
\begin{equation*}\displayfit{Gram22}{.996}{%
\frac{\prod_{v\in E_d}(1-vY)}{1-xY}
 \begin{cases}
 1 & \eta=0,\\
 d-\sum_{v\in E_d}(1-vY)^{-\eta}+(1-xY)^{-\eta} & \eta>0 .
 \end{cases}
}\end{equation*}
For a node exponent vector $c=(c_1',\ldots,c_{2+d}')$ write $|c|$ for its sum. Let $e(c)=\prod_i\binom1{c_i'}$ and $e_i(c)$ the same product with the $i$th upper index changed to $1-\eta$. Use generalized integer binomials. The coefficient at $E_d^c x^hY^{|c|+h}$ of this right factor is
\begin{equation*}\displayfit{Gram23}{.996}{%
R_\eta(c,h)=(-1)^{|c|}
 \begin{cases}
 e(c)&\eta=0,\\
 (d+\binom{\eta+h}h)e(c)-\sum_i e_i(c)&\eta>0.
 \end{cases}
}\end{equation*}
Expand $e^{x-b}$ as $x^q(-b)^p/(q!p!)$ summed over $p,q\ge 0$ and the left factor using the coefficient $\binom{1-\xi}k$. The divided difference of $x^{d+k+h+q}$ at $2+d$ nodes is the complete homogeneous polynomial $h_{k+h+q-1}(E_d)$, defined as zero for a negative index. This follows by expanding $1/\prod_{v\in E_d}(x-v)$ at infinity. In particular every monomial of that degree has coefficient one.

For the target exponent vector $m_*=(i,j)$ or $(i,j,1)$ use $0\le c\le m_*$, $0\le p\le j-c_2'$ and $k,h,q\ge 0$ with $k+h+q=|m_*|-|c|-p+1$. Sum
\begin{equation*}\displayfit{Gram24}{.905}{%
(-1)^{i+d+p}\frac{i!\,j!\,c_0}{p!\,q!}
 \binom{1-\xi}{k} R_\eta(c,h)\,
 C_{mn}(k+\xi,h+|c|+\eta,u).
}\tag{9}\end{equation*}
The sign includes substitution of the nodes $-a$ and, if present, $-t$. Call the result $J$ for $d=0$ and $I$ for $d=1$. The Gram matrix is $J+I+I^\top$.

The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/gram.py}{standard-library computation} evaluates (9) exactly. The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/check.py}{full checker} compares all 484 ordered entries, including both derivative orderings and every joint mark, with the integer table in the certificate.
\clearpage
\renewcommand{\runninghead}{A Poisson derivation}
\hypertarget{Poisson}{}\pdfbookmark[0]{The Gram matrix by Poisson summation}{outlinePoisson}
{\sffamily\bfseries\small\color{accent}SUPPORTING NOTE 3\par}
{\fontsize{19}{22}\selectfont\color{ink}\bfseries The Gram matrix by Poisson summation\par}\vspace{3pt}
For the derivative orders $i,j\in\{1,2\}$ the following argument recovers (1) of \hyperlink{Gram}{Gram.md} independently of the twisted second moment theorem, including its coefficient assumptions. It explains which four shifts in the public Lean development are needed. Use the same notation with $X_0=T/(2\pi)$ and $\int W=1$. Write $x_h,y_k$ for the two bounded real mollifier vectors supported on squarefree integers at most $H=T^\theta$. First only these hypotheses are needed. Write $F_{i,x}=L^{-i}\zeta^{(i)}(\rho)\sum_h x_h h^{-\rho}$, $e(v)=\exp(2\pi i v)$, $L=\log X_0$, $u_m=\log m/L$ and $i,j\in\{1,2\}$. Put
\begin{equation*}\displayfit{Poisson1}{.996}{%
B=nmh/k,\quad Y=Y_{h,k}=X_0 k/h,\quad y=\ell nm/Y ,
}\end{equation*}
\begin{equation*}\displayfit{Poisson2}{.905}{%
\mathcal A_{ij}(x,y_\bullet;V,c)=
 X_0^{-1}\sum_{h,k\le H}\frac{x_h y_k}{k}
 \sum_{m,n,\ell\ge1} c(n)\,(-u_m)^i(-u_B)^j e(-\ell B)V(y).
}\tag{10}\end{equation*}
Here $y_\bullet$ distinguishes the coefficient vector from the scalar argument of $V$. Set $c_0(n)=1_{n=1}$, $\lambda(n)=\Lambda(n)/L$ and $V_0(y)=W(y)(1+\log y/L)$. Then
\begin{equation*}\displayfit{Poisson3}{.905}{%
E_T F_{i,x}\overline{F_{j,y_\bullet}}
 =\mathcal A_{ij}(x,y_\bullet;V_0,c_0)
 -\mathcal A_{ij}(x,y_\bullet;W,\lambda)
 -\overline{\mathcal A_{ji}(y_\bullet,x;W,\lambda)}
 +O_A(L^{-A}).
}\tag{11}\end{equation*}
\Needspace{5\baselineskip}\section*{1. Obtaining (11)}

Use the truncation, Gaussian smoothing and explicit formula in \S{}\S{}2.1--2.2 of \hyperlink{Mixed}{the mixed proof}, with truncation parameter $D=T^{3/2}$. Both derivatives have the smoothed polynomials with coefficients $(-u_m)^i\phi(m/D)$ and $(-u_{m'})^j\phi(m'/D)$. This larger truncation is useful since the retained terms have $m\ll T^{1+\theta}$. The same Euler--Maclaurin proof gives arbitrary power accuracy. On the critical line the product of all four polynomials is $O(DH)$. Replacing $W(t/T)$ by its convolution with $\pi^{-1/2}e^{-t^2}$ costs $O(DH/T^2)=o(1)$ after averaging. In the gamma term replace the normalized gamma bracket times this smoothed weight by the Gaussian smoothing of $V_0(t/T)$ with the same cost. Both smoothings differ from their unsmoothed functions by $O(T^{-2})$ and the real gamma bracket is $\log(t/(2\pi))+O(T^{-2})$ on $[T/2,3T]$. Outside this interval Gaussian decay suffices. The poles $\pm i/2$ are exponentially suppressed, and prime powers $n>T^{10}$ have negligible total by Gaussian decay in the log frequency. Use \href{https://arxiv.org/pdf/math/0511092#page=3}{Goldston and Gonek, Lemma 1} separately on the real trigonometric components as in the mixed proof.

The gamma term has $n=1$. In the first prime orientation the Fourier frequency is $T\log(B/m')$ with $n$ multiplying $mh$ as in (10). The other orientation is its conjugate with both sides exchanged. Apply Poisson summation in $m'$. For $B>4D$ the original inner sum is negligible by rapid Fourier decay. Otherwise the integral for $\ell\in\mathbb Z$ after substitution $m'=Be^{-v/T}$ is
\begin{equation*}\displayfit{Poisson4}{.996}{%
\frac{1}{2\pi}\int_{\mathbb R}\widehat V(v)
 e^{-v/(2T)-v^2/(4T^2)}
 (-u_B+v/(TL))^j\,\phi(Be^{-v/T}/D)\,
 e(-\ell B e^{-v/T})\,dv,
}\end{equation*}
where $\widehat V(v)=\int V(t)e^{-ivt}dt$. The prefactor after Poisson is $1/(X_0 k)$ since $\sqrt B/\sqrt{hmkn}=1/k$. The zero extension in $m'$ is smooth by the Gaussian in the log. Repeated integration by parts gives $O_N((1+|\ell|B/T)^{-N})$ uniformly. Derivatives acting on the reciprocal phase supply exponentials $e^{O_N(|v|/T)}$ absorbed by the Gaussian. The difference from
\begin{equation*}\displayfit{Poisson5}{.996}{%
(-u_B)^j\phi(B/D)e(-\ell B)V(2\pi\ell B/T)
}\end{equation*}
is $O(T^{-1}(1+|\ell|B/T))$ by the mean value theorem for the amplitude and the quadratic Taylor remainder for the phase, integrated against the rapidly decreasing transform. Here $|\log B|\ll L$ on the retained range.

For $|\ell|B/T\le T^\varepsilon$ the errors have normalized total
\begin{equation*}\displayfit{Poisson6}{.996}{%
\ll T^{-2+\varepsilon}
 \sum_{h,k\le H}\frac1k
 \sum_{mn\le4D k/h}
 \left(1+\frac{T^{1+\varepsilon} k}{mnh}\right)
 \ll T^{-2+\varepsilon}H(D+T^{1+\varepsilon})L^3=o(1)
}\end{equation*}
for sufficiently small fixed $\varepsilon$. The complementary tail is negligible by the first estimate. The compact height support forces $\ell>0$ and $B\ll T$, $m\ll TH\ll D$. Both cutoffs are then one. The errors save a fixed power of $T$ and hence are $O_A(L^{-A})$ for each fixed $A>0$. This proves (11).

\Needspace{5\baselineskip}\section*{2. Passing to the Ramanujan mean}

Write $g=(h,k)$, $h=gH_1$, $k=gK$. Replace the phase in all three expressions by
\begin{equation*}\displayfit{Poisson7}{.905}{%
r_K(M)=\frac1{\varphi(K)}\sum_{a\bmod K}^{*}e(-aM/K),
 \qquad M=\ell nm.
}\tag{12}\end{equation*}
This equals the average of the same phase over reduced residue classes modulo $k$. For any fixed $A>0$ the total error is $O_A(L^{-A})$.

For $n=1$, split $m\ell\asymp Y$ at $m\le\sqrt{2Y}$, so $\ell\le\sqrt{2Y}$ in the complementary region. Fix the shorter variable $v$. If $K\mid v$ there is no discrepancy. For any fixed reduced residue $a\bmod K$, the sum in the other variable is $\ll\|av/K\|^{-1}$ by a geometric sum and partial summation, since the log factors and $V_0$ have bounded variation there. Summing over $v$ with $K\nmid v$ costs $O((\sqrt Y+K)\log(2K))$ uniformly in $a$, applicable also to the mean. Since $KH_1\le H^2=o(T)$, $K\le\sqrt Y$ for large $T$. The total error is
\begin{equation*}\displayfit{Poisson8}{.996}{%
\ll T^{-1/2}\log T\sum_{h,k\le H}(hk)^{-1/2}
 \ll T^{-1/2+\theta}\log T .
}\end{equation*}
For the prime term use the exact identity
\begin{equation*}\displayfit{Poisson9}{.905}{%
\log B=L+\log y-\log\ell.
}\tag{13}\end{equation*}
It suffices to handle the convolutions $x*(\log^i)*(\log^v)*\Lambda$ with $0\le v\le j\le 2$ and height kernels $W(y)(\log y)^q$, $0\le q\le 2$.

Here is the required variant of \S{}3 of \hyperlink{Mixed}{the mixed proof}. Its outer denominator variable $h$ there is $k$ here, the numerator variable $n$ there is $h$ here, and $m$ there runs over $\ell nm$ here. Use $\psi=\theta$. The separation of the conductor in \S{}3.1 is unchanged up to (7). In its notation fix $g,\Delta,a,E,R$ and set $l=\Delta E$, $M_0=aRT/E$. The sum in the primitive character is over $Pj\asymp M_0$ with $P\le T^\theta$, bounded coefficient at $P$ and coefficient $c(lj)$ at $j$ where $c=(\log^i)*(\log^v)*\Lambda$. Explicitly
\begin{equation*}\displayfit{Poisson10}{.996}{%
c(lj)=\sum_{d_1d_2d_3=l}\sum_{b_1b_2b_3=j}
 (\log(d_1b_1))^i(\log(d_2b_2))^v\Lambda(d_3b_3)
 1_{(b_1,d_2d_3)=1}1_{(b_2,d_3)=1}.
}\end{equation*}
Take $d_1$ as the gcd of the first convolution factor with $l$ and $d_2$ as the gcd of the second with $l/d_1$. If $d_3>1$, the last factor vanishes unless $d_3$ is prime and $b_3$ is a power of that prime, including the zeroth power.

In the small conductor proof one of the $b_i$ has dyadic length $\gg T^{(1-\theta)/3}$ on the support. For a long free logarithmic factor, use inclusion--exclusion over divisors of $l$ for its coprimality restriction, then complete periods and partial summation. This costs $\ll \tau(l)R L^{O(1)}$. For long $b_3$ use the sparse bound or Siegel--Walfisz as in \S{}3.2. Thus (9) there holds with an extra factor $\tau(l)\tau_3(l)$. For large conductors use the same two-term identity for $\Lambda$ in the case $d_3=1$ and keep all factors independent of the conductor after Mellin separation. There is just one more free variable than in \S{}3.3. The grouping proof only uses the product scale $M_0$ and upper bounds on the individual lengths. For a single long free variable the same inclusion--exclusion followed by Pólya--Vinogradov costs $\ll \tau(l)\sqrt R L^{O(1)}(1+|t|)$ at Mellin frequency $t$. In the remaining large sieve argument the coprimality restrictions can be left in the individual coefficients, as they do not depend on the conductor. The square-sum majorant uses at most seven convolution factors. This proves (11) of that proof with the same extra factor $\tau(l)\tau_3(l)$. Since $l=\Delta E$ is squarefree this factor is $6^{\omega(l)}$, summable with the final harmonic weights at a cost of fixed powers of $L$ by the Euler product. The two cutoff parameters can therefore be chosen to give arbitrary logarithmic savings.

\Needspace{5\baselineskip}\section*{3. The common four-shift principal sum}

Let $\sigma_\alpha(m)=m^{-\alpha}$. For independent small shifts define
\begin{equation*}\displayfit{Poisson11}{.996}{%
A_{\alpha,\nu,\beta}={\bf1}*\sigma_\alpha*
             (\mu\,\sigma_\nu)*\sigma_{\nu+\beta},
\quad
 P_V=\frac1{X_0}\sum_{h,k\le H}\frac{x_h y_k}k(k/h)^w
 \sum_{M\ge1}r_K(M)A_{\alpha,\nu,\beta}(M)V(M/Y).
}\end{equation*}
Here $\mathbf 1$ is the constant one function. Substitute
\begin{equation*}\displayfit{Poisson12}{.905}{%
(\alpha,\nu,\beta,w)=((a+b)/L,b/L,t/L,b/L).
}\tag{14}\end{equation*}
At $t=0$ the last two convolutions collapse to the convolution unit. Their derivative at zero with respect to $t$ is $-\lambda\,\sigma_\nu$ by $\mu*\log=\Lambda$. For $M=m n\ell$ the remaining power $(k/h)^w m^{-\alpha} n^{-\nu}$ equals $e^{-au_m-bu_B}$. Thus (11) after replacement is obtained by applying $\partial_a^i\partial_b^j$ to the sum of $P_{V_0}|_{t=0}$, $\partial_t P_W|_{t=0}$ and the reflected prime term with the vectors and $a,b$ exchanged. Conjugation disappears after (12) since all derivatives at zero are real. The signs of both prime terms are included by differentiating.

For $\Re z$ sufficiently large the Dirichlet series in $M$ is
\begin{equation*}\displayfit{Poisson13}{.996}{%
Z(z)\prod_{p\mid K}\left(1-\frac{p}{p-1}Z_p(z)^{-1}\right),
 \qquad Z(z)=\frac{\zeta(z)\zeta(z+\alpha)\zeta(z+\nu+\beta)}{\zeta(z+\nu)},
}\end{equation*}
where $Z_p$ is the Euler factor of $Z$. Indeed $r_p(M)$ is $1$ for $p\mid M$ and $-1/(p-1)$ otherwise. Mellin inversion multiplies this by $Y^z\int V(y)y^{z-1}dy$. Use the separated small circles of \hyperlink{Gram}{Gram.md}. Shift to $\Re z=\sigma=3/4$. RH gives polynomial growth of the reciprocal throughout the swept strip. To see this, apply Borel--Carathéodory to $\log\zeta$ on a disc centered at $2+i\tau$ of radius $1.45$ for $|\tau|\ge 4$, using the polynomial upper bound for $\zeta$ and the bounded center value of its logarithm. A concentric radius $1.35$ suffices, and bounded heights use continuity of the reciprocal. The product over $K$ on the new line is $O_\varepsilon(K^{-\sigma+\varepsilon})$ by direct expansion of each factor. Rapid vertical decay then gives total normalized error
\begin{equation*}\displayfit{Poisson14}{.996}{%
\ll_\varepsilon T^{\sigma-1}
 \sum_{gH_1,gK\le H}\frac{K^\varepsilon}{g K H_1^\sigma}
 \ll_\varepsilon T^{-(1-\sigma)(1-\theta)+2\varepsilon}.
}\end{equation*}
This is a power saving uniformly on the circles.

The poles are at $z=1+(x-b)/L$, $x\in E_d$ from (2), with $d=0$ for $\beta=0$ and $d=1$ for the prime term. Here $x$ is a node. The scalar residue of $Z$ is exactly $G_x$ of \hyperlink{Gram}{Gram.md}. For $p\mid K$ put $S=p^{-1-x/L}$. At this residue
\begin{equation*}\displayfit{Poisson15}{.996}{%
1-\frac{p}{p-1}Z_p(z)^{-1}
 =1-\frac{\prod_{u\in E_d\setminus\{x\}}(1-p^{u/L}S)}{(1-S)^d}
 =S C_p
}\end{equation*}
with exactly the two local factors $C_p$ computed there. Moreover
\begin{equation*}\displayfit{Poisson16}{.996}{%
\frac{(k/h)^{b/L}Y^{1+(x-b)/L}}{kX_0}\prod_{p\mid K}S
  =\frac{e^{x-b}}{gH_1K}H_1^{-x/L}.
}\end{equation*}
The Mellin transforms of $W,V_0$ at these points are $1+O(1/L)$ uniformly. This factor multiplies the whole arithmetic sum, so its error can be taken after the Euler product evaluation. We have recovered the identical terms used on the circles in \hyperlink{Gram}{Gram.md}. Its inversion, local factor estimates, Cauchy argument and endpoint closure now prove the same answer. Only the elementary Euler product calculation in \hyperlink{Gram}{Gram} is needed from that note after the residues are obtained.
\clearpage
\renewcommand{\runninghead}{Rational arithmetic}
\hypertarget{Arithmetic}{}\pdfbookmark[0]{Reproducing the rational calculation}{outlineArithmetic}
{\sffamily\bfseries\small\color{accent}SUPPORTING NOTE 4\par}
{\fontsize{19}{22}\selectfont\color{ink}\bfseries Reproducing the rational calculation\par}\vspace{3pt}
Run \texttt{python -B verification/check.py} from the project root with Python 3.10 or newer. No optional packages are used. Keep assertions enabled. This note explains what the arithmetic checks, alongside the \hyperlink{Proof}{analytic argument}.

\Needspace{5\baselineskip}\section*{1. A direct evaluation of the mixed table}

Notation follows \hyperlink{Mixed}{Mixed}. In the prime-divisor table of Section 4.2, $u$ is the total of the unselected variables, $v$ the sum of the $j$ extra variables. In the $j=0$ row also add the forward-prime contribution
\begin{equation*}\displayfit{Arithmetic1}{.996}{%
u^2-V\quad (i=1),\qquad -u^3+2uV-U\quad(i=2),
}\end{equation*}
where $V$ and $U$ are the second and third power sums of the unselected coordinates. Multiply by the taper at the total selected sum plus $v$. For a positive mark also multiply by the sum of $r$th powers over both selected sets and the extras. For no mark the multiplier is one. Keeping $j=0,1,2,3$ separate gives a check on the cancellation leading to the shorter formula in Section 1 of \hyperlink{Mixed}{Mixed}.

All letters are finite sums of $(c+mt)1_{0\le t\le h}$, with $10h$ an integer. For example, the $k$th hat is
\begin{equation*}\displayfit{Arithmetic2}{.996}{%
((k+1)/10-t)_+-2(k/10-t)_++((k-1)/10-t)_+ .
}\end{equation*}
For one letter of degree $d$ choose $a$ selected slots of sum $x$ and $b=d-a$ unselected slots of sum $y$. Include the sign and ordering factor $(-1)^a/(a!b!)$. When $n>0$ variables have fixed sum $s$, their unweighted density in $s$ is $s^{n-1}/(n-1)!$. The conditional mean of the sum of their $r$th powers is
\begin{equation*}\displayfit{Arithmetic3}{.996}{%
M(n,r)s^r,\qquad M(n,r)=\frac{n!\,r!}{(n+r-1)!},\qquad r>0.
}\end{equation*}
For $n=0$ the density becomes $\delta_0$ and the marked power sum vanishes. We use $M(n,0)=1$ to denote absence of a mark.

Distribute $u^p$ between letters by the binomial theorem. Each power sum is additive over its groups. A typical term on a single letter contains $y^p$, a $t$th power sum of the unselected variables and an $r$th power sum of the selected variables, with zeros denoting absent factors. Write $q=b+p+t$. Integrating out $y$ for $b>0$ gives
\begin{equation*}\displayfit{Arithmetic4}{.996}{%
\frac{M(b,t)}{(b-1)!}
 \int_0^{h-x}y^{q-1}(c+m(x+y))\,dy
 =
 \frac{M(b,t)(q-1)!}{(b-1)!}
 \frac{(h-x)^q}{q!}
 \left(c+\frac{mqh}{q+1}+\frac{mx}{q+1}\right)
}\end{equation*}
for $0\le x\le h$. With $b=0$, only $p=t=0$ survives and the result is just the original kernel. Multiply by $M(a,r)x^{a+r-1}/(a-1)!$ for $a>0$. For $a=0$ evaluate the unmarked expression at zero using the unit atom.

Use the basis of translated measures
\begin{equation*}\displayfit{Arithmetic5}{.996}{%
E_{\lambda,n}(dx)=1_{x>\lambda}\frac{(x-\lambda)^{n-1}}{(n-1)!}\,dx
 \quad(n>0),\qquad E_{\lambda,0}=\delta_\lambda.
}\end{equation*}
A polynomial restricted to $[0,h]$ is its expansion on $[0,\infty)$ minus the expansion of the same polynomial about $h$ on $[h,\infty)$. Only its integrals against Lebesgue measure are used in this subtraction. Atoms have already been separated. The beta integral gives $E_{\lambda,n}*E_{\mu,k}=E_{\lambda+\mu,n+k}$.

The $j$ extra primes, with their $1/j!$ and a power $v^\ell$, have coefficient $M(j,r)(j-1+\ell+r)!/((j-1)!j!)$ on $E_{0,j+\ell+r}$ if the mark is assigned there, taking $r=0$ if absent. Use the unit atom when $j=0$ with no power or mark. Combining these measures with the two letter measures and integrating against the taper uses only
\begin{equation*}\displayfit{Arithmetic6}{.996}{%
\int (1-2x)_+^m\,E_{\lambda,n}(dx)
     =\frac{2^m m!}{(m+n)!}(1/2-\lambda)_+^{m+n}.
}\end{equation*}
This identity includes $n=0$. It is the final step of \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/mixed.py}{mixed.py}.

\Needspace{5\baselineskip}\section*{2. Storage and signs}

Each table has a positive integer \texttt{den} and rows of integers. The two rectangular arrays $B$ and $X$ use every column in each row. Square arrays use upper triangles, with row $i$ starting at the diagonal. In (6) of \hyperlink{Proof}{Proof} the subscript 0 denotes the combined good class and 2 the class of multiplicity at least three. The arrays called \texttt{R0}, \texttt{I0}, \texttt{R2}, \texttt{I2} act on real vectors.

The earlier scalar full-width test is absorbed into the first ten rows and columns of the full box matrix, $L_{\rm full}=L+\lambda ee^\top/2$ where $e_{a,i}=1_{i=0}$. The three matrices used in (4) are checked in their original scales. Each of the two reflected forms has external multiplier $1/2$. An auxiliary prefix table is cross-checked by expressing every unit box as its terminating prefix minus its starting prefix, with prefix zero omitted. Neither the earlier scalar nor the prefix matrix is an additional term in (6).

\href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/boxes.py}{boxes.py} treats the letters and their complex conjugates as formal variables. It expands ordered monomials, including the four products from every pair of reflected rows. Both identities have zero residual. The Lean verification instead identifies a monomial with its conjugate after taking real parts. It checks partitions of 19,901 and 61,775 summand slots into 2,485 keys per class. A bit mask verifies coverage of all slots and the total length proves that none is repeated. The group labels are untrusted hints. The equality of the keys and cancellation of the integer coefficients are checked in each group.

\Needspace{5\baselineskip}\section*{3. Positivity and rounding}

The Python check uses fraction-free symmetric elimination. At each step the pivot equals the current leading principal determinant of the numerator matrix. This follows by the bordered-minor identity for adjacent elimination steps. All divisions must be exact and all pivots positive. Hence Sylvester's criterion applies. The script also checks the diagnostic inverse expression by verifying the integer identity $HU=vB$ for the solved numerator matrices and the corresponding integer $v$.

The Lean proof uses a different sufficient condition. For a symmetric integer numerator $A$ it verifies a positive integer scale $s$, a rectangular integer array $Y$ and a nonnegative integer $e$ with
\begin{equation*}\displayfit{Arithmetic7}{.996}{%
|(s(A-I)-YY^\top)_{ij}|\le e,\qquad n e < s .
}\end{equation*}
The entrywise error has quadratic form of absolute value at most $e(\sum |x_i|)^2\le ne\sum x_i^2$. This gives strict positivity of $A$. The integer data can be generated by approximate factorization without trusting the program that prepared them.

The stored fit has denominator $10^9$. The projection proof uses it directly, so its accuracy is immaterial once its score is verified. For every real $X$, the difference between the inverse-based and fitted quadratic forms is exactly
\begin{equation*}\displayfit{Arithmetic8}{.996}{%
(X-H^{-1}B)^\top H(X-H^{-1}B).
}\end{equation*}
In \texttt{Finite979.json} the field \texttt{claim} is the initial search threshold $979/1000$. The field \texttt{fitScore} is the attained rational bound used in the theorem and in \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/score.json}{the candidate fraction}. The field \texttt{score} gives the inverse-based comparison. For the stored data the two scores differ by less than $3.5\cdot10^{-12}$ in fraction units.

\Needspace{5\baselineskip}\section*{4. Which rows cross the threshold?}

Keep all words, window matrices, $Z$ and $\Omega$ fixed. For a subset $S$ of detector rows, take the principal submatrix $H_S$ and corresponding rows $B_S$. Positive definiteness of $H$ gives $H_S>0$. Completing the same square with these submatrices shows that the best score in this restricted fit is
\begin{equation*}\displayfit{Arithmetic9}{.996}{%
\langle Z,B_S^\top H_S^{-1}B_S\rangle-\langle\Omega,O\rangle .
}\end{equation*}
The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/compare.py}{row comparison} solves each system over the rationals. With only the first fifteen rows, all from $\zeta'$, the score is $96.2029138914\%$. Adding the four unmarked $\zeta''$ rows gives $97.8608683686\%$. Adding the three marked $\zeta''$ rows gives $97.9007072337\%$. These figures are rounded down.

The last three rows contribute about $0.03984$ percentage points in this order. Even the best fit in the first nineteen rows of this fixed certificate falls short of $97.9\%$. These comparisons impose no upper bound on a method that also varies the pointwise certificate or the words. Only the fixed rational fit enters the proof.

A finite subset check makes this comparison sharper. Number rows from one in the order of the data file. If the optimum of a subset is below $979/1000$, all further deletions also fail, since any fit after deletion extends to the original subset by inserting zero rows. Delete rows in increasing order and stop each failing branch. This tests 342 subspaces over the rationals and covers all $2^{22}$ subsets. The smallest successful size is 19. An optimal choice of that size omits rows 5, 11 and 15. These are the first-derivative rows with degree and mark $(5,0),(2,3),(3,4)$. Every passing subset contains rows 1 through 4 and 16 through 22. Rounding the optimal fit on the indicated 19 rows to the nearest multiple of $10^{-7}$ gives a score exceeding $0.97900093489$. This last check is an independent arithmetic diagnostic. The 22-row proof uses the stored denominator $10^9$.

\Needspace{5\baselineskip}\section*{5. A check that detects a missing prime term}

The \href{https://github.com/woznickiainslie141-dot/zeta-simple-or-double/blob/0cdac590bb6bb4bb9d73953439d690982ef5a158/verification/probes.py}{small-domain tests} independently check the combined second-order formula on the six words $1,z_1,z_1^2,z_3,z_4,z_5$ for all seven tapers. Their 42 integrals use monomials on simplices and a square. Each is also repeated after dropping the forward prime contribution. Both evaluations are compared with exact predictions.

The constant word alone cannot detect this omission. With two unselected primes, of log coordinates $x,y$, the term $-u^3+2uV-U$ equals $-xy(x+y)$. In $z_1^2$ the two assignments cancel the symmetry factor. A nonempty selection leaves at most one unselected prime and the correction then vanishes. Thus for every unmarked second-order row the missing contribution is
\begin{equation*}\displayfit{Arithmetic10}{.996}{%
-\int_0^{1/2}\int_0^{1/2}x^2y^2(x+y)\,dx\,dy
 = -2\frac{(1/2)^4}{4}\frac{(1/2)^3}{3}=-\frac{1}{768}.
}\end{equation*}
The marked rows have no contribution here because the selected set is empty. The three-prime word $z_5$ detects the omission for marked rows.
\end{document}